\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=26mm,bottom=27mm]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{194560}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={When do global twists detect local Gowers norms?},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{prop}[thm]{Proposition}
\numberwithin{equation}{section}
\newcommand{\subsect}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\newcommand{\N}{\mathbb N}
\newcommand{\C}{\mathbb C}

\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\D}{\mathbb D}

\newcommand{\E}{\mathbb E}
\newcommand{\ind}{\mathbf 1}

\newcommand{\dd}{\,\mathrm d}
\newcommand{\bZ}{\widehat{\Z}}
\newcommand{\cP}{\mathcal P}

\newcommand{\cD}{\mathcal D}
\newcommand{\conj}{\mathcal C}

\newcommand{\cA}{\mathcal A}
\newcommand{\Prb}{\mathbb P}
\newcommand{\ov}[1]{\overline{#1}}

\newcommand{\cJ}{\mathcal J}
\newcommand{\cN}{\mathcal N}

\newcommand{\cL}{\mathcal L}

\newcommand{\ip}[2]{\langle #1,#2\rangle}

\newcommand{\fast}[2]{#1\succ #2}
\begin{document}
\begin{center}
{\LARGE\bfseries When do global twists\\[3pt] detect local Gowers norms?\par}
\vspace{12pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}

\begin{abstract}
On $[X,2X]$ let a bounded multiplicative function act on
the part of $n$ supported on primes up to $y$, and let an
arbitrary bounded weight act on the remaining cofactor.
Suppose that on average the result has large Gowers norm
of fixed order $s$ on intervals of length at least $H$.
How much multiplicativity forces a large global sum in a
residue class of bounded modulus, after twisting by $n^{-it}$
with $|t|\ll (X/H)^s$?

Assuming the generalized Riemann hypothesis for Dirichlet
$L$-functions, we propose a proof that the universal
implication holds exactly when $y$ grows faster than every
fixed power of $\log(10+X/H)$, as $H,y\to\infty$.
At order one only RH for the zeta function is needed
and the class restriction can be omitted.
The obstruction is unconditional. For
$y=(\log(X/H))^{c+o(1)}$ with $X/H\to\infty$ and
$0<c<2e^{-\gamma}$, where $\gamma$ is Euler's constant,
even signs can have asymptotically maximal local norms
at every fixed order while all global Gowers norms tend to zero after
any fixed number of shifted logarithmic twists of polynomial
height. Here the local maximum allows intervals at distance
at most a sufficiently large fixed multiple of their length.
The construction uses a cutoff determined by the Dickman
distribution.

We also give two necessary and sufficient growth conditions
for formulas with prescribed twists at several affine forms.
The proof combines synchronization on a graph of prime
dilations with a concentration estimate in a band of
Mellin frequencies. A projection and a sieve bound quantify
the loss below the detection threshold.
\end{abstract}
\setcounter{tocdepth}{1}
\makeatletter
\renewcommand*{\l@section}[2]{\addvspace{.19em}\@dottedtocline{1}{0pt}{1.8em}{#1}{#2}}
\makeatother
\tableofcontents
\clearpage
\section{From short intervals to a single twist}\label{sec:detection}

A sign can be constant on long stretches and still have
mean close to zero. If those stretches are the arcs of
$n^{it}$ on the circle, a global sum against a suitable
frequency may recover the sign. Suppose now that we have
removed all prime factors of $n$ up to $y$ before assigning
the sign. Does this invariance under multiplication by small
primes force some such frequency to work?

Here is one reason to expect a transition. Put $Q=X/H$
and suppose $Q\to\infty$. A power $n^{iT}$ with
$Q^{1/4}\le T\le Q^{1/2}$ varies by $O(Q^{-1/2})$ on a
length $H$ interval in $[X,2X]$. Write
\[
          S_y(n)=\prod_{p\le y}p^{v_p(n)},\qquad R_y(n)=n/S_y(n).
\]
For a suitable $T$ in this range and $y=\log Q$ we will have
\begin{equation}\label{eq:toy}
 \frac1X\sum_{X\le n\le 2X}
           |R_y(n)^{iT}-n^{iT}|
 \ \ll\ \sum_{p\le y}\frac{|p^{iT}-1|}{p-1}=o(1).
\end{equation}
The inequality follows by telescoping the prime powers
and counting multiples. Consequently even a sign read from
a fixed partition of the circle into arcs can be copied
almost everywhere using just the cofactor $R_y(n)$.
Indeed the points $n^{iT}$ become equidistributed by
comparison of their fixed powers with an integral. Only
a small proportion are close to arc endpoints.

A sign given by two semicircles would have a large first
Fourier coefficient. We will instead use signs on many
arcs whose \emph{every} Fourier coefficient is small.
A second issue is that a small Fourier coefficient on the
circle says little by itself about a high order uniformity
norm on the integers. We will show that even after an
adversarial choice of shifted logarithms at most one
Fourier mode can contribute to that norm. Beyond
$y=\log Q$, the same construction leaves a calculable
fraction of the local signal.

\subsection{The test and the observable}

Let $X\to\infty$ through positive real values. Set
$J_X=[X,2X]\cap\Z$ and let $H$ be a positive integer
tending to infinity, $H\le |J_X|$. From now on put
$Q=\max(1,X/H)$. A fixed aperture $C_0>0$ specifies the
integer intervals
\[
 \cJ_H(x)=\{J\subset J_X:\ |J|\ge H,\quad
                         \operatorname{dist}(x,J)\le C_0|J|\}.
\]
For an integer $s\ge1$ let $d_s=2^s$ and define
\begin{align}
 \|G\|_{U^s(J)}^{d_s}
   &=\E_{n,\mathbf h}\prod_{\omega\in\{0,1\}^s}
                       \conj^{|\omega|}G(n+\omega\cdot\mathbf h),
                                                       \label{eq:cube}\\
 \cN_{s,H}(G)&=\frac1X\sum_{x\in J_X}
           \sup_{J\in\cJ_H(x)}\|G\|_{U^s(J)} .        \label{eq:norm}
\end{align}
Here $\conj$ denotes complex conjugation. The average is uniform
on all integer tuples for which every argument lies in $J$,
including tuples with negative or zero steps. Thus $U^1$
is the modulus of the mean, a seminorm. We use the word
norm also in this case. Write $e(v)=\exp(2\pi i v)$ and
$\D=\{z\in\C: |z|\le1\}$.

Let $2\le y\le X$, $y\to\infty$. We study arrays
\begin{equation}\label{eq:site}
         F(n)= f(S_y(n)) B(R_y(n)),\qquad f,B:\N\to\D,
\end{equation}
where $f$ is multiplicative on coprime integers with $f(1)=1$
and $B$ is unrestricted. In particular, the values at prime
powers need not be powers of the values at primes. All
functions may depend on $X$. For integer $m\ge1$, $A>0$ put
\begin{equation}\label{eq:detector}
 D_s(F;m,A)=\max_{b\bmod m}\ \sup_{|t|\le A Q^s}
  \left|\frac1X\sum_{\substack{n\in J_X\\n\equiv b\bmod m}}
                                     F(n)n^{-it}\right|.
\end{equation}
The scale $Q^s$ comes from removing the Taylor polynomial
of degree $s-1$ of $t\log n$ on a window. Its remainder
is of order at most $|t|Q^{-s}$ there.

For $Z\ge 1$ we write $\fast{u}{Z}$ when $u$ grows faster
than every fixed positive power of $\log(10+Z)$. Precisely,
\[
       \fast{u}{Z}\quad\Longleftrightarrow\quad
        \frac{\log u}{\log\log(10+Z)}\longrightarrow\infty .
\]
In particular, $\fast{u}{Z}$ with $Z$ bounded means $u\to\infty$.
Throughout, GRH means the generalized Riemann hypothesis for
Dirichlet $L$-functions, including RH for $\zeta$.
For this input see Alp\"oge's announcement with Claude
and the Lean formalization in \cite{Alpoge}, or
\cite[Corollary 1.2]{OAI} over the rationals. We state the
dependence on these results explicitly.

\begin{thm}[Detection]\label{thm:detect}
Assume GRH. For the given $X,H,y$ and any fixed $s\ge1$,
the following are equivalent.
\begin{enumerate}
\item $\fast yQ$.
\item For all arrays \eqref{eq:site},
\begin{equation}\label{eq:invisible}
 D_s(F;m,A)\longrightarrow0\quad
           \text{for every fixed $m,A$}
 \quad\Longrightarrow\quad \cN_{s,H}(F)\longrightarrow0 .
\end{equation}
\end{enumerate}
If $\fast yQ$, the positive direction also holds with
$\cN_{s,H}(\psi F)$ on the right for any $\D$-valued $\psi$
of bounded period. For $s\ge2$, $\cN_{s,H}(F)=o(1)$
implies the detector bounds for arbitrary bounded arrays,
without GRH or a threshold hypothesis.

At $s=1$ only RH for $\zeta$ is required. In this case
if $\fast yQ$ then for each such $\psi$,
\begin{equation}\label{eq:oneiff}
 \cN_{1,H}(\psi F)=o(1)
   \quad\Longleftrightarrow\quad
       D_1(\psi F;1,A)=o(1)\quad\text{for every fixed } A.
\end{equation}
The implication from left to right in \eqref{eq:oneiff}
is unconditional for all $y\to\infty$.
\end{thm}

In particular a fixed positive lower bound on the local
quantity in the first regime forces a large sum in
\eqref{eq:detector} with bounded $m,A$. Otherwise one can
take a sequence along which all tests up to successively
larger fixed bounds fail. At order one, when testing
$F$ alone, \eqref{eq:oneiff} uses only unrestricted sums.
It would be wrong in the reverse passage from small local
means to require every class sum to be small. The periodic
sign $(-1)^n$ has vanishing
local means in \eqref{eq:norm} but is constant on each
parity class. This array is allowed by \eqref{eq:site}
by putting $f(2^j)=-1$ for $j\ge1$, $f(p^j)=1$ at
odd primes and $B=-1$.

\begin{thm}[Signs]\label{thm:signs}
Suppose $Q\to\infty$ and
\[
     \frac{\log y}{\log\log Q}\longrightarrow c<\infty,
             \qquad \rho_c=\frac1{\max(1,c)} .
\]
Unconditionally there are $B_X:\N\to\{-1,1\}$ such that
$F(n)=B_X(R_y(n))$ satisfies, simultaneously for all
fixed $s\ge1$ and $C_0>0$,
\begin{equation}\label{eq:signlimit}
                         \cN_{s,H}(F)\longrightarrow\rho_c .
\end{equation}
Yet for any fixed positive integers $b,D$,
\begin{equation}\label{eq:signglobal}
 \sup_{\substack{|\alpha_j|\le D,\ |t_j|\le X^D\\1\le j\le b}}
 \left\| F(n)\exp\left(-i\sum_{j=1}^b t_j\log(n+\alpha_j)\right)
                       \right\|_{U^s(J_X)}=o(1).
\end{equation}
The $\alpha_j$ are real and need not be separated.
One may insert the indicators of an arbitrary subinterval
and a residue class of bounded modulus inside the norm
in \eqref{eq:signglobal}, retaining the normalization on $J_X$.
\end{thm}

If $\fast yQ$ fails, pass to such a subsequence and use
the zero weight elsewhere to disprove \eqref{eq:invisible}.
The next bound addresses the size of what can be missed.

\begin{thm}[Size of the undetected part]\label{thm:size}
Suppose $Q\to\infty$. Set
\[
      c=\liminf\frac{\log y}{\log\log Q},\qquad
      \lambda=\liminf\frac{\log H}{\log\log Q},\qquad
      c_s=\begin{cases}
             c & s=1,\\
             \min(c,\lambda/5)&s=2,\\
             \min(c,\lambda/20)&s\ge3 .
          \end{cases}
\]
There is an absolute $C_*$ such that under GRH, for
all \eqref{eq:site} satisfying the detector bounds on
the left of \eqref{eq:invisible},
\begin{equation}\label{eq:upper}
       \limsup\cN_{s,H}(F)\le\min(1,C_*/c_s).
\end{equation}
At $s=1$ one may take $C_*=4$, assume only RH for $\zeta$
and replace $F$ throughout by $\psi F$ for any $\D$-valued
$\psi$ of bounded period, requiring only the unrestricted
tests on the right of \eqref{eq:oneiff}.
At $c_s=0,\infty$ take the continuous extensions $1,0$.
\end{thm}

Thus when the ratio for $y$ tends to a finite $c\ge1$,
the order $1/c$ is attained up to an absolute factor at
order one and, for $s\ge2$, when $c_s=c$. The constants
$5$ and $20$ are sufficient exponents from the graph
estimates. We do not claim their optimality. The zero
conclusion in Theorem~\ref{thm:detect} for $c=\infty$
holds at every order regardless of $\lambda$.

\subsection{The effect of choosing the interval}

One might expect the limit $1/c$ to be best possible
for $c>1$. In fact the maximum over nearby intervals
in \eqref{eq:norm} can favor one sign. By using also the
\emph{size} of the cofactor we can balance the global
mean without giving up entire blocks of that sign.

\begin{thm}[A gain at every positive aperture]\label{thm:bias}
Suppose $Q\to\infty$ and $\log y/\log\log Q\to c$
with $1<c<\infty$. For every fixed $C_0>0$ there are
signs as in Theorem~\ref{thm:signs} satisfying all its
global bounds and
\begin{equation}\label{eq:gain}
                   \liminf\cN_{s,H}(F)>1/c
                   \qquad(s\ge1\text{ fixed}).
\end{equation}
In particular the following bounds are attainable,
without hypotheses on zeros.
\begin{enumerate}
\item If $r\ge2$ is an integer with $1-1/r\ge c e^\gamma/2$,
one can achieve $\cN_{s,H}(F)\to1$ at every aperture
$C_0\ge r$. Here $\gamma$ is Euler's constant. Such an
$r$ exists for every $1<c<2e^{-\gamma}=1.12291\ldots$.
\item For every $\epsilon>0$ one can fix $C_0$ so that
for every sufficiently large fixed $c$ there are signs
with $\liminf\cN_{s,H}(F)\ge(2-\epsilon)/c$.
\end{enumerate}
In each case the same sequence of signs works at every
fixed order.
\end{thm}

For instance $r=20$ gives the maximal limit up to
$c=1.06677\ldots$. The condition on $r$ is sufficient.
We make no claim of a sharp transition there.

\section{What changes when the twists are prescribed?}\label{sec:prescription}

Choosing a good frequency after the observation is essential in
one direction of Theorem~\ref{thm:detect}. A different problem
asks whether a specified character and frequency give a valid
approximation. This problem has a sharp answer also for products
at several affine forms.

\subsection{The factors in the formula}

Fix $k\ge1$ and
\[
      L_j(n)=a_jn+b_j=a_j(n+\beta_j),\qquad
      a_j\in\N,\quad b_j\in\Z,\qquad
      \beta_1,\ldots,\beta_k\ \text{distinct}.
\]
Take arrays $F_j$ as in \eqref{eq:site} with thresholds
$y_j\to\infty$, $y_j\le X$. Let $\psi$ be a $\D$-valued
function of bounded period, and put
\begin{equation}\label{eq:product}
                    A(n)=\psi(n)\prod_j F_j(L_j(n)).
\end{equation}
Prescribe primitive Dirichlet characters $\chi_j$ of
bounded conductors and real heights $t_j$ with
\begin{align}
  &\max_j\cD(f_j,\chi_j n^{it_j};y_j)\ll1,\qquad
     \cD(f,g;y)^2=\sum_{p\le y}\frac{1-\Re(f(p)\ov{g(p)})}{p},
                                                          \label{eq:distance}\\
  &\max_j |t_j|\le X^D,\qquad
         \left|\sum_j t_j\right|\le T,\qquad 1\le T\le X^D ,
                                                          \label{eq:box}
\end{align}
where $D>0$ is fixed. Frequencies of opposite signs on
two forms can be much larger individually than $T$.

Write $L=\log X$. At one site temporarily omit the index and
choose $2\le z\le y$ containing the primes of the conductor.
To keep all small-prime effects, replace only the part
above $z$ by the twist. The remaining scalar must account for
the weight on the cofactor. Following \cite[(2.2)--(2.5)]{R} set
\begin{align}
 H_z(n)&=f(S_z(n))\chi(R_z(n)) R_z(n)^{it},\qquad
                         P_z(n)=H_z(n)n^{-it},              \label{eq:Hz}\\
 m_z&=\frac1X\sum_{n\le X}f(S_y(n)/S_z(n))B(R_y(n))
                          \ov{\chi(R_z(n))}R_z(n)^{-it}.    \label{eq:mz}
\end{align}
In particular $F(n)n^{-it}$ is the product of $P_z(n)$
and the summand in \eqref{eq:mz}. It is the average of
the latter that appears, even for a form with slope $>1$.

For the corresponding function on the profinite integers
$\bZ=\prod_p\Z_p$, decompose $\chi$ on the units as
$\prod_{p\mid q}\chi_p$ for $q$ its conductor. Put
\begin{equation}\label{eq:theta}
    \Theta(v)=\prod_{p\mid q}\chi_p(v_p^*),\qquad
    P_z(v)=\Theta(v)
              (f\ov{\Theta}\,n^{-it})(S_z(v)).
\end{equation}
Here $v_p^*$ is the unit part of the $p$-coordinate and
$S_z(v)$ is formed from its valuations and those of
the other primes up to $z$. These are defined almost
everywhere for Haar probability. On positive integers
$\Theta$ is completely multiplicative, equals $\chi$
on units and gives exactly \eqref{eq:Hz} in \eqref{eq:theta}.
Now put
\begin{align}
 z_j&=\min\{L^{1/4},\exp((\log y_j)^{1/3})\},\qquad
                   m=\prod_j m_{j,z_j},                   \label{eq:cut}\\
 P(v)&=\psi(v)\prod_jP_{j,z_j}(L_j(v)),\qquad
             \Phi(u)=\sum_j t_j\log L_j(u),\qquad
             A_0(n)=mP(n)e^{i\Phi(n)}.                    \label{eq:model}
\end{align}
Use the same definitions for any other cutoffs explicitly
indicated. Each occurrence of $P(n)$ uses the specified
values on positive integers.

For an integer interval $J$ let $J^*=[\min J,\min J+|J|]$.
Use the cube formula \eqref{eq:cube} on $\bZ$ with independent
Haar base and steps, and on a real interval with Lebesgue
measure on the admissible tuples normalized by their volume.
The profile we ask for is
\begin{equation}\label{eq:profile}
\begin{split}
 \frac1X\sum_{x\in J_X}\sup_{J\in\cJ_H(x)}
 \bigg|\,\|A\|_{U^s(J)}^{d_s}
  - |m|^{d_s}\|P\|_{U^s(\bZ)}^{d_s}
      \|\exp(i\Phi)\|_{U^s(J^*;\R)}^{d_s}\,\bigg|=o(1).
\end{split}
\end{equation}

\begin{thm}[Prescribed twists]\label{thm:prescribed}
Fix the forms, $C_0,s,D$ as above and sequences of
$X,H,T,y_j$. Write $y_{(1)}\le y_{(2)}\le\cdots$ for the
ordered thresholds. Assuming GRH, the following are equivalent.
\begin{enumerate}
\item The thresholds satisfy
\begin{equation}\label{eq:two}
          \fast{y_{(1)}}{(Q+T)},\qquad
          \fast{y_{(2)}}{X} \quad\text{if } k\ge2 .
\end{equation}
\item For all data \eqref{eq:product}--\eqref{eq:box},
\begin{equation}\label{eq:replacement}
                         \cN_{s,H}(A-A_0)=o(1).
\end{equation}
\item For all such data, \eqref{eq:profile} holds.
\end{enumerate}
Each failure of \eqref{eq:two} gives unconditional
counterexamples to both universal conclusions on the
given forms, already with $f_j=\psi=1$ and trivial characters.
\end{thm}

The quantifiers allow any fixed bounds on conductors, distances
and periods. The choices may vary subject to those bounds.
As throughout the paper, the asymptotic assertions are
sequential, hence uniform in this sense. No specified rate of
divergence beyond the stated hypotheses is understood.

For instance take $H=\lfloor X/\log X\rfloor$ and $T=Q$.
In a pair of forms the smaller threshold may be
$\exp((\log\log\log X)^2)$ provided the larger grows
faster than every power of $\log X$. Repeating that small
threshold at both forms can invalidate the formula. Indeed
a cofactor twist and its inverse can cancel across the forms
on the entire interval, even when each scalar is small.
Alternatively, if $T$ is a fixed positive power of $X$, even
a single such small threshold can cause failure for the
constant observation $A=1$. We give the three constructions
in Section~\ref{sec:examples}.

\subsection{Relation to earlier work}

For one multiplicative function, the height in
\eqref{eq:detector} has a long history. At $s=2$,
Matom\"aki, Radziwi\l\l\ and Tao
\cite[(6) and Theorem 1.4]{MRTF} give the Taylor obstruction
and an inverse theorem with height $X^2/H^{2-\rho}$ for
$H=X^\theta$, $0<\theta<1$, $0<\rho<1/8$.
Matom\"aki, Radziwi\l\l, Tao, Ter\"av\"ainen and Ziegler
\cite[Theorem 1.5]{MRTTZ} obtain the scale $Q^s$ in the
pretentious distance at every fixed order, for
$X^\theta\le H\le X^{1-\theta}$, $0<\theta<1/2$.
At $s=2$, Walsh \cite[Theorem 1.1]{Walsh} reaches
$H\ge(\log X)^{K(\eta)}$ under GRH, where $\eta$ is the
lower bound for average local Fourier correlation.
For an unconditional quantitative result see
Pilatte \cite[Theorem 1.3]{Pilatte}. Here we ask for a
large sum of the original array. Once $B$ is arbitrary,
two choices with identical small-prime data can give
very different twisted sums.

Even multiplicativity on restricted sets of primes has
precedents. Pilatte \cite[Notation C.2 and Proposition C.10]{Pilatte}
uses sequences that factor over three prime intervals on a
sifted support. His Theorem C.14 passes from coherent local
frequencies to pretentiousness for multiplicative functions.
At order one, compare Matom\"aki and Radziwi\l\l\
\cite[Theorem 9.2]{MRII} for approximation by twisted means
on a sifted set, and Menon
\cite[(3.4), (3.5) and Remark 3.6]{Menon} for prime ranges
with a separated final interval. Section~\ref{sec:layers}
uses this type of separation to reach a prescribed range
of finite reciprocal mass. The estimate must allow both
a large coefficient and a cofactor with no structure
above the threshold.

We use two specific
synchronization theorems of Vojdanovski
\cite[Theorems A.14 and A.17]{Vhex} and adapt the
nonabelian reduction in his Section~A.34. In our application
the size of the prime labels is governed by the number of
windows. The window length can far exceed that number.
We also need to come back to the original array, with a
height of order at most $Q^s$. Keeping the filtration on the
vertices and controlling a whole band of frequencies at
once will be important for this.

The continuous and profinite factors in \eqref{eq:profile}
come from \cite[Theorem 7.2]{E}. For the weights in
\eqref{eq:site}, \cite[Theorem 2.1 and Corollary 2.3]{R}
give a global formula with one exceptional threshold and a
local formula when all thresholds satisfy $\fast{y_j}X$.
The proof there uses transfer results for weighted correlations,
including the methods in \cite{M}. We use the replacement
at the larger thresholds and the elimination of unspecified
sites from
\cite{R}. The new range in the positive assertion of
Theorem~\ref{thm:prescribed} allows a threshold as small as
permitted by $Q+T$ alone. We give a separate argument
for identifying the scalar after removing a twist of
unrestricted height. We do not seek here to find simultaneous
twists for several forms when none are supplied.

\subsection{How the arguments fit together}

Sections~\ref{sec:resonator}--\ref{sec:signs} prove the
first sign construction. Section~\ref{sec:bias} explains
the gain from a size cutoff. In the positive direction there are two
distinct passages from local to global. The first gives
a \emph{common} logarithm on many blocks but leaves a
different scalar phase on each one. The second removes
these scalars by showing that positive quadratic mass in
a band of width $O(Q)$ forces a large individual coefficient.
Sections~\ref{sec:averages}--\ref{sec:band} prove both steps
for a linear class of approximations by sums over a prime.
At order one we use the short-interval method of
Matom\"aki and Radziwi\l\l\ \cite{MR} to keep this last
step even for exceptionally short windows, in
Section~\ref{sec:layers}.
Sections~\ref{sec:projection}--\ref{sec:sieve} use this
linearity to treat primes in a range of finite reciprocal
mass. Finally Sections~\ref{sec:identification}--\ref{sec:examples}
recover the arithmetic parameters, handle shorter lengths,
and prove the criterion for prescribed twists.

\section{Window estimates}\label{sec:ingredients}

We record three ways of passing between different scales.
On $J_X$ use the measure assigning mass $1/X$ at each integer.
Write $\ip{U}{V}=X^{-1}\sum U\ov V$ and $\|U\|_p$ for
the corresponding norms. On other integer intervals the
word average means division by cardinality.

\subsect{Cutting into blocks}
The number of cubes in an interval $J$ is $\asymp_s|J|^{s+1}$,
by bounding all steps and by taking small positive steps.
Zero extension to a cyclic group of order between
$2^{s+2}|J|$ and $2^{s+3}|J|$ after translation gives the
same cube sum, with a different normalization. Indeed a
cube supported on the interval lifts uniquely, by the
relations on its faces. Thus the triangle inequality holds,
and monotonicity on the group gives
\begin{equation}\label{eq:means}
      |\E_J G|\ll_s\|G\|_{U^s(J)},\qquad
      \|G\|_{U^s(J)}^{d_s}\ll_s \E_J |G| \quad(|G|\le1).
\end{equation}
The second bound just retains one vertex. For $J\in\cJ_H(x)$
the right side is controlled by the centered discrete maximal
function of $|G|$ evaluated at $x$, up to a constant depending
on $s,C_0$. By its $\ell^2$ bound, for uniformly bounded
arrays,
\begin{equation}\label{eq:maximal}
           \cN_{s,H}(G)^{d_s}\ll_{s,C_0,\|G\|_\infty}\|G\|_1^{1/2}.
\end{equation}

We use the block inequality of \cite[(6.7)]{E},
also \cite[(12.4)]{R}. For $|G|\le1$, $a\le|J|$ integral
and $I_v=[v,v+a)\cap\Z$,
\begin{equation}\label{eq:pave}
   \|G\|_{U^s(J)}^{d_s}\ll_s \frac a{|J|}
       +\frac1{|J|}\sum_{I_v\subset J}\|G\|_{U^s(I_v)} .
\end{equation}
Indeed partition into blocks of length $a$ with two end
pieces of smaller length. Cubes meeting those pieces cost
$O_s(a|J|^s)$ before normalization. Fix the blocks for the
base and its $s$ neighbors. Each other vertex has $O_s(1)$
possible blocks by its affine expression. The cube sum with
all blocks assigned is bounded by $O_s(a^{s+1})$ times
the norm on the base block. To apply Gowers--Cauchy--Schwarz,
translate the base and steps according to the first $s+1$
blocks, so all assigned supports lie within $O_s(a)$,
and use zero extension as above on a sufficiently large
group of order $\asymp_s a$. Sum and average the partition
offset. The same maximal inequality gives for $a\le H$
\begin{equation}\label{eq:short}
 \cN_{s,H}(G)^{d_s}\ll_{s,C_0}
      \frac aH+\left(\frac1X\sum_{I_v\subset J_X}
                              \|G\|_{U^s(I_v)}^2\right)^{1/2}.
\end{equation}
This permits testing on a small fixed fraction of $H$, or
on a fixed length sent to infinity last.

\subsect{From a global sum to local norms}
Let $s\ge2$. We prove the implication from small local norms
to small twisted sums in Theorem~\ref{thm:detect}, for
arbitrary bounded arrays.
Partition $J_X$ into intervals $I$ of lengths in $[H,2H]$.
Remove the Taylor polynomial of degree $s-1$ of $-t\log n$
at the left endpoint of each. Multiplication by its exponential
with factor $i$ preserves $U^s(I)$ exactly by differencing.
For $|t|\le A Q^s$ the remainder in the variable
$(n-\min I)/|I|$ has derivative bounded in terms of $s,A$.
Thus its exponential can be approximated uniformly to fixed
accuracy $\eta>0$ by a bounded sum of linear phases with
bounded coefficients, by reflection to a circle of length two
and Fej\'er approximation. The class indicator has such an
expansion exactly, with coefficient absolute sum one.
Linear phases also preserve the norm for $s\ge2$. Apply
\eqref{eq:means} and average over $I$ with weights $|I|/X$.
Every $I$ is allowed at all its own points. It follows that
$D_s(G;m,A)\ll_{s,A,\eta}\cN_{s,H}(G)+O(\eta)$ for
$|G|\le1$, proving the assertion.

This argument also works in the forward use of a real
phase on a single block. If the $s$-th derivative in
$n/X$ is $O(Q^s)$ on it, the same Taylor remainder can be
made nearly constant on boundedly many subintervals.
In that application we keep the polynomial part in a test
of degree $s-1$.

\section{Matching the small primes}\label{sec:resonator}

We begin the proof of Theorem~\ref{thm:signs}. Throughout
Sections~\ref{sec:resonator}--\ref{sec:signs}, $Q\to\infty$
and $y\le(\log Q)^{C}$ for some fixed $C$. We need both
alignment below a certain prime and cancellation above it.
For the first task we use a short resonator as in
\cite[(16.1)]{R}, in the tradition of \cite{Sound}.
The second task will fix the exact size in \eqref{eq:signlimit}.

\begin{lem}\label{lem:resonator}
Put $d=\lceil(\log\log Q)^3\rceil$ and $Z=(\log Q)/d^2$.
There is a choice $Q^{1/4}\le U\le Q^{1/2}$ such that
\begin{equation}\label{eq:resonance}
  \sum_{p\le\min(Z,y)}\frac{|1-p^{iU}|}p=o(1),\qquad
  \sum_{Z<p\le y}\frac{p^{ilU}}p=o(1)
          \quad(0\ne l\in\Z\text{ fixed}).
\end{equation}
The same conclusions hold with $Q$ replaced throughout
by any parameter tending to infinity and with $y$ up to
a fixed power of its logarithm.
\end{lem}

\begin{proof}
Give $U$ density on this interval proportional to
\[
                \left|\prod_{p\le Z}\sum_{a=0}^{d-1}p^{iaU}\right|^2 .
\]
Before squaring the indices are distinct by unique
factorization, and bounded by $\exp(O(d Z))=Q^{o(1)}$.
Even after insertion of a bounded number of fixed integral
powers of primes up to $y$, each frequency is the logarithm
of a ratio of positive integers $\le Q^{o(1)}$. Each nonzero
frequency therefore has modulus at least $Q^{-o(1)}$.
The contribution of all off-diagonal terms to the uniform
average over the interval is $O(Q^{-1/2+o(1)})$.
The diagonal for the mass has size $d^{\pi(Z)}$.
Inserting $p^{iU}$ for $p\le Z$ keeps a fraction $1-1/d$
of that diagonal count. Thus the expected first sum is
$O((1+\log\log y)/\sqrt d)+o(1)$ by Cauchy--Schwarz.
The mean square of the second is $\sum_{Z<p\le y}p^{-2}+o(1)$:
primes above $Z$ are absent from the resonator, so that
two such primes must agree to give a diagonal. Both bounds
tend to zero. First take any finite list of $l$ and then
let its length increase sufficiently slowly.
\end{proof}

For $y=\log Q$ the reciprocal mass between $Z$ and $y$
is $o(1)$ by Mertens' theorem, proving \eqref{eq:toy}.
More generally put
\[
                        u_l(n)=S_y(n)^{-ilU}.
\]
If $\log y/\log\log Q\to c<\infty$, then for fixed
$l\ne0$,
\begin{equation}\label{eq:euler}
 \int_{\bZ}u_l(v)\dd v
     =\prod_{p\le y}\frac{1-1/p}{1-p^{-ilU}/p}
     =\exp\left(-\sum_{Z<p\le y}\frac1p+o(1)\right)
       \longrightarrow \rho_c .
\end{equation}
Indeed the small primes contribute $o(1)$ to the logarithm
by the first bound of \eqref{eq:resonance}. At larger primes
sum the first-order term using the second, with total
remainder $O(1/Z)$. Since $\log Z\sim\log\log Q$,
the real exponent tends to $-\log\max(1,c)$. Both the
argument and the modulus in \eqref{eq:euler} are controlled.

\subsection{A divisor approximation that allows coincidences}

We will need to average products of $u_l$ at many different
translations. The following estimates hold for arbitrary
$U$ and with $y\le(\log X)^C$. They hold also for any
function of $S_y(n)$ bounded by one. First expand
\[
       u_l(n)=\sum_{a\mid n}c_l(a),\qquad
 c_l(p^j)=u_l(p^j)-u_l(p^{j-1})\quad (j\ge1),
\]
with $c_l$ multiplicative. These coefficients are supported on
integers with all prime factors at most $y$, with
$|c_l(p^j)|\le2$. More generally the expansion of
$b(S_y(n))$, $|b|\le1$, uses the coefficients
$(b\circ S_y)*\mu$ in Dirichlet convolution. These vanish
off the same smooth integers by cancellation at any prime
above $y$. Their moduli at $a$ are bounded by $2^{\omega(a)}$
by expanding over squarefree divisors, where $\omega(a)$
counts distinct prime factors. The following estimates
use only these bounds. For every fixed integer $m\ge1$ and
$\eta>0$, truncation to $a\le X^\eta$ has $L^m$ error $o(1)$
on $[1,C'X]$ with measure $1/X$ at each point for fixed
$C'>0$, and on Haar probability. Indeed, with
$\sigma=1/(2m\log y)$, taking absolute values and counting
multiples of the least common multiple bounds the $m$-th
power of the error norm by
\begin{align}
 C'' X^{-m\eta\sigma}
   \prod_{p\le y}
   \sum_{a_1,\ldots,a_m\ge0}
     2^{\#\{j:a_j>0\}}
        p^{\sigma\sum a_j-\max_j a_j}
       &\ll_{m,C'} X^{-m\eta\sigma}(\log y)^{O_m(1)}=o(1).
                                                        \label{eq:truncate}
\end{align}
For the local bound, group by $r=\max a_j\ge1$.
The terms are at most $O_m((r+1)^m)(p^{-1+m\sigma})^r$,
where $p^{m\sigma}\le e^{1/2}$ and $m\sigma=o(1)$.
The sum for $r\ge1$ is $O_m(1/p)$. Also, by the same
Euler majorant,
\begin{equation}\label{eq:cost}
         \sum_{a\le X^\eta}|c_l(a)|
   \le X^\eta\sum_{a\ge1}\frac{|c_l(a)|}a
   \ll X^\eta(\log y)^{O(1)} .
\end{equation}

By H\"older and telescoping, products of a fixed number of
translates can be truncated at $o(1)$ cost in mean absolute
value with normalization $1/X$, uniformly for integer
translations taking the arguments into $[1,C'X]$. This
holds even for coincident arguments. It holds as well under
Haar measure and for fixed nonconstant integral affine forms
with positive slopes on such intervals. For the last statement
use injectivity on the integers and the bounded density of
the image measure on $\bZ$.

\subsection{The part seen on a fixed block}

At distinct fixed translates and for fixed nonzero $l_1,\ldots,l_m$
we have
\begin{equation}\label{eq:fixedshifts}
  \frac1X\sum_{n\in J_X}\prod_{j=1}^m u_{l_j}(n+b_j)
                                  \longrightarrow\rho_c^m .
\end{equation}
Truncate with $m\eta<1$. Each tuple of divisors gives
one residue class or none. Passing to Haar measure costs
$O(X^{-1+m\eta+o(1)})$ in total by \eqref{eq:cost}.
Undo the truncation. At each fixed prime all local factors
tend to one by \eqref{eq:resonance} and dominated convergence.
Outside the primes dividing a nonzero difference $b_i-b_j$,
the roots are disjoint. At such a prime the joint mean is
the product of the separate means up to $O_m(p^{-2})$,
as follows on expanding each factor around one. Summing
the errors above an arbitrarily large fixed prime proves
\eqref{eq:fixedshifts} by \eqref{eq:euler}.

In particular, for each $l\ne0$ and $s\ge1$ fixed,
\begin{equation}\label{eq:centered}
                 \cN_{s,H}\big((u_l(n)-\rho_c)n^{ilU}\big)=o(1).
\end{equation}
For a fixed length $a$, average the $d_s$-th powers of the
block norms over the starts. On each block $n^{ilU}$ varies
by $O_l(aU/X)=o(1)$. The proportion of cubes with coincident
vertices is $O_s(1/a)$, since a nonzero linear form in the
steps must vanish. For every other cube the mean at fixed
offsets tends to zero by expanding the centered factors
and using \eqref{eq:fixedshifts}, with either sign of $l$.
The omission of $O(a)$ endpoints costs $o(1)$.
Apply \eqref{eq:short} after rescaling by two, use
power means, and let $a\to\infty$ last. This step needs
no relative size condition on $H$ and $y$.

\section{Oscillation with merging shifts}\label{sec:oscillation}

A linear combination of logarithms with very large
coefficients can have little variation because two shifts
nearly agree. We measure its size by moments, without
inverting a matrix of the shifts. In this section $U$ is
as in Lemma~\ref{lem:resonator}. Fix an integer $l$, possibly
zero, and let
\begin{align*}
 f_*(n)&=lU\log n-\sum_{j=1}^b t_j\log(n+\alpha_j),\\
 c_r^*&=X^{-r}\left(lU\,0^r-\sum_{j=1}^b t_j\alpha_j^r\right),
           \qquad R_*=\max_{0\le r\le b}|c_r^*| ,
\end{align*}
with $0^0=1$, $|\alpha_j|\le D$, $|t_j|\le X^D$
and fixed positive integers $b,D$.

\begin{lem}\label{lem:oscillation}
If $R_*\to\infty$, then for every fixed $s\ge1$,
\[
                   \|u_l(n)e^{if_*(n)}\|_{U^s(J_X)}=o(1).
\]
The assertion holds also with $u_l$ replaced by any
bounded function of $S_y(n)$, and
with any of the restrictions in Theorem~\ref{thm:signs}.
\end{lem}

\begin{proof}
We extend the derivative argument of \cite[Lemma 7.1]{R}
to moving shifts and to the cube sum. Up to a constant,
uniformly for $1\le v\le2$,
\begin{equation}\label{eq:movetaylor}
 f_*(Xv)=c_0^*\log v+
            \sum_{r=1}^b\frac{(-1)^{r-1}c_r^*}{r v^r}
                +O_{b,D}(R_*/X).
\end{equation}
Any fixed number of derivatives in $v$ is allowed with
the corresponding constants. Indeed the unscaled moments
$X^r c_r^*$ satisfy the recurrence with characteristic
polynomial $z\prod_j(z-\alpha_j)$. Its coefficients are
bounded, even when roots coincide. Hence for $r>b$
the unscaled moments are bounded by
$C_{b,D}^{r+1}X^b R_*$, giving the remainder by the
convergent logarithm expansions.

Fix the integer steps in the cube and put
$\lambda_\omega=\omega\cdot\mathbf h/X$.
Discard choices with two $\lambda_\omega$ closer than a
fixed $\delta>0$. The cost in normalized cube mass is
$O_s(\delta+1/X)$ by counting for each difference.
It suffices on the remaining choices to prove cancellation
in the base sum divided by $X$, uniformly in the steps.
The allowed values of $v=n/X$ satisfy
$1\le v+\lambda_\omega\le2$ and lie in an interval which may
be cut down further. The class restriction, when present,
is empty or one class in $n$.

Write $g(v)$ for the alternating sum of
$f_*(X(v+\lambda_\omega))$ on this interval. After dividing
by $R_*$ and taking limits of the shifts and coefficients
on a subsequence, the derivative of the main term is a
nonzero rational function. In fact, each translate has a
distinct pole, with nonzero leading coefficient from the
highest surviving moment, including a simple pole if only
$c_0^*/R_*$ survives. This observation applies also to
every higher derivative. All rational degrees at a fixed
derivative order are bounded in terms of that order, $s,b$.

\subsect{The range $R_*\le X^{1/4}$}
The integral of $\exp(ig(v))$ is $o(1)$ uniformly on
subintervals. This follows by extraction as above and
integration by parts away from arbitrarily short
neighborhoods of the finitely many limiting zeros of the
first derivative. An interval shrinking to a point costs
$o(1)$ directly. For the arithmetic amplitude use
\eqref{eq:truncate} on the $d_s$ translated factors.
Comparison on each resulting progression with the integral
divided by the modulus, after normalization by $X$, costs
$O((1+R_*)/X)$ by the variation bound. The total error is
$O(X^{-3/4+d_s\eta+o(1)})$ by \eqref{eq:cost}.
The multiplier of the common integral is the Haar mean of
the truncated product with the class restriction, of modulus
at most $1+o(1)$ by \eqref{eq:truncate}. Thus even arbitrarily
slow growth of $R_*$ suffices.

\subsect{The range $R_*>X^{1/4}$}
Fix an integer $d>2D+10$. On each of boundedly many
subintervals there is a bounded order $d'\ge d$ with
$|g^{(d')}(v)|\asymp R_*$. To see this, the rational
derivative of order $d$ of the normalized main term is
nonzero as a function and has zeros of bounded multiplicity.
By compactness, the maximum of the absolute values of
a fixed finite string of derivatives starting at $d$ is
bounded below at every admissible point. The constants can
depend on $\delta$. Bounds for the next derivatives give
the partition, and \eqref{eq:movetaylor} preserves the bounds.

On a progression of step $q\le X^{1/10}$, the derivative
in the progression index is of size $\asymp R_*(q/X)^{d'}$.
With $N\asymp X/q$ large enough to dominate the length,
this lies between $N^{-d'+1/8}$ and $N^{-1/8}$.
The elementary derivative estimate in
\cite[Section 4.3]{E}, recalled in the proof of
\cite[Lemma 7.1]{R}, gives $O(N^{1-\gamma})$ for some
fixed $\gamma>0$, uniformly on subintervals. Here one uses
the second derivative estimate and then van der Corput
differencing, with the margin $1/8$ bounded away from zero.
Take $\eta$ in \eqref{eq:truncate} so small that
$d_s\eta<\min(1/10,\gamma/2)$. The least common multiple
of the divisors and the fixed class modulus is admissible.
The total coefficient cost $X^{d_s\eta+o(1)}$ from
\eqref{eq:cost} is absorbed by the saving.

Both ranges give the required uniform bound at fixed
separation. Letting $\delta\downarrow0$ proves the lemma.
\end{proof}

\section{One sign for all orders}\label{sec:signs}

We combine the arithmetic and oscillatory estimates with
the classical Rudin--Shapiro construction \cite{Rudin}.
For the recurrence and its history see \cite[p.~2]{Erdelyi}.
Put $P_0=D_0=1$ and
\[
 P_{r+1}(z)=P_r(z)+z^{2^r}D_r(z),\qquad
 D_{r+1}(z)=P_r(z)-z^{2^r}D_r(z).
\]
At $M=2^r$ the coefficients of $P_r$ in degrees $0$ to
$M-1$ are signs and $|P_r(z)|^2+|D_r(z)|^2=2M$ on
the unit circle. Give $g_M(e(v))$ on
$[j/M,(j+1)/M)$ the sign of the coefficient of $z^j$.
Its $l$-th Fourier coefficient is the product of
$\int_0^{1/M} e(-lv)\dd v$ and $P_r(e(-l/M))$. In particular
\begin{equation}\label{eq:flat}
                     \sup_l |\widehat g_M(l)|\le\sqrt{2/M}.
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:signs}]
First fix $M$ and put $F_M(n)=g_M(R_y(n)^{iU})$.
Both $R_y(n)^{iU}$ and $n^{iU}$ become equidistributed
on $J_X$ by Lemma~\ref{lem:oscillation} at order one with
all $t_j=0$ and $l\ne0$. Consequently on each of these
sequences we can approximate $g_M$ by its Fej\'er sums
with arbitrarily small mean absolute error in the limit.
Indeed the absolute error at fixed rank is Riemann integrable
on the circle and its Haar mean tends to zero with the rank.
The errors are bounded by two. Thus \eqref{eq:means} and
\eqref{eq:maximal} control their global and local norms
also after arbitrary multiplication by weights bounded by one.

By \eqref{eq:centered} applied to the nonconstant modes of
each finite sum, and then approximation,
\begin{equation}\label{eq:copy}
 \cN_{s,H}\left(F_M(n)-\rho_c\, g_M(n^{iU})
                       -(1-\rho_c)\widehat g_M(0)\right)=o(1).
\end{equation}
The number of arc boundaries met by $n^{iU}$, counting
successive turns, is $O(M(1+U))$. Thus the proportion
of points within $H$ of such a crossing is $O(M(1+U)/Q)=o(1)$.
At every other point a length $H$ block containing it gives
norm one for $g_M(n^{iU})$. The trivial upper bound gives
$\cN_{s,H}(g_M(n^{iU}))=1+o(1)$. By \eqref{eq:flat} and
\eqref{eq:copy} the local norm of $F_M$ differs from $\rho_c$
by at most $(1-\rho_c)\sqrt{2/M}+o(1)$.

For the global bound take a fixed Fej\'er sum first.
At most one index $l$ satisfies
$|lU-\sum_j t_j|<U/3$. At every other index $R_*\ge U/3$
in Lemma~\ref{lem:oscillation}. Their finitely many norms
are uniformly $o(1)$, and the single remaining coefficient
costs at most $\sqrt{2/M}$. Take the upper limit in $X$
and then let the approximation rank tend to infinity.
This proves the same upper bound $\sqrt{2/M}$ for the
upper limit in \eqref{eq:signglobal} with $F_M$.

Finally choose $M=M(X)$ tending to infinity sufficiently
slowly through powers of two, diagonalizing over $s,b,D$,
integer bounds on the class modulus and integer apertures.
For any fixed real aperture the upper bound at the next
integer applies. The lower estimate uses blocks containing
the point and the error in \eqref{eq:copy} at the larger
aperture. The functions $B_X(d)=g_{M(X)}(d^{iU})$ have all
the asserted properties.
\end{proof}

In fact one may insert any further polynomial phase of
fixed degree with arbitrary real coefficients in
\eqref{eq:signglobal}. Increase the order to the larger of
$s$ and one plus that degree, using zero extension and
monotonicity on the same sufficiently large cyclic group.
The extra phase drops out of every surviving cube at the
higher order. The simultaneous assertion in
Theorem~\ref{thm:signs} then applies.

\section{Using the size of the cofactor}\label{sec:bias}

We prove Theorem~\ref{thm:bias}. Throughout this section
$1<c<\infty$. We want to make one sign more common on
the circle. Its contribution to the mean must then be
compensated. The cofactor gives us a second coordinate
on which to make this adjustment.

For intuition, on the event $R_y(n)\ge X/Z^\theta$
with $0<\theta<1$ we have $S_y(n)\le2Z^\theta\le Z$
eventually. Thus on this event the resonator has matched
\emph{every} prime that can occur in the small part.
We may give the sign $+1$ on just this event and a
prescribed family of arcs, and $-1$ everywhere else.
To get mean zero we need the event to have mass at
least $1/2$. Its mass tends to $\theta e^{-\gamma}/c$,
as we will see. This is the source of $2e^{-\gamma}$
in the theorem. To obtain a gain for larger $c$, we
have to allow some unmatched primes into the event.

\subsection{The Dickman law under a rotation}

Under Haar probability put $V_y=\log S_y/\log y$.
Let $V$ be the sum of the points of a Poisson process
of intensity $\dd u/u$ on $(0,1]$ and write
$\Delta(x)=\Prb(V\le x)$. This is the standard Dickman
distribution, and $V_y$ converges to $V$ in law
\cite[(3.3) and Theorem 3.6]{BM}. We include the calculation
to obtain also the rotated limit.

The sum defining $V$ is finite almost surely since its
expectation is one. By independent increments, first away
from zero and then by passage to the limit,
\[
             \E e^{zV}=\exp\left(\int_0^1
                          (e^{zu}-1)\frac{\dd u}{u}\right)
                     \qquad (z\in\C).
\]
Finiteness at positive real $z$ follows by monotone
convergence and gives domination for the other parameters.
Changing to the coordinate $-\log u$ gives a homogeneous
Poisson process of rate one. Its first arrival and the
independent remaining gaps show that $V$ has the law
$U_0(1+V')$ with $U_0$ uniform on $(0,1)$ and $V'$ an
independent copy of $V$. Thus $\Delta$ is continuous
and strictly increasing on $[0,\infty)$, since $V'$ has
unbounded support. We will use
\begin{equation}\label{eq:tailratio}
              1-\Delta(cx)=o(1-\Delta(x))
                                 \qquad(x\to\infty,\ c>1).
\end{equation}
Indeed the exponential moment at $z=\log x$ gives the
logarithmic upper bound $-cx\log x+x$ for the tail at $cx$,
using $(e^{zu}-1)/u\le e^z-1$. For $0<\eta<1$ fixed,
require exactly $\lfloor x/(1-\eta)\rfloor+1$ points in
$(1-\eta,1]$. The Poisson probability gives a logarithmic
lower bound $-x\log x/(1-\eta)+O_\eta(x)$ for the tail at
$x$. Choose $1/(1-\eta)<c$.

At $v\in\R$ fixed, the Euler product gives
\[
  \log\E_{\rm Haar} e^{iv V_y}
     =\sum_{p\le y}\frac{e^{iv\log p/\log y}-1}p+o(1)
          \ \longrightarrow\ \int_0^1(e^{ivu}-1)\frac{\dd u}u ,
\]
where the logarithm is defined by the local series.
The terms of orders $\ge2$ tend to zero by domination by
$O(p^{-2})$. Use Mertens away from zero in the scaled
variable and $\sum_{p\le w}(\log p)/p\ll\log w$ near zero.
This proves the distributional limit. For $0<x\le1$
the exact mass of $S_y=a$ for $a\le y^x$ is
$a^{-1}\prod_{p\le y}(1-1/p)$. Thus
\begin{equation}\label{eq:dickmanfirst}
                    \Delta(x)=x e^{-\gamma}\qquad(0\le x\le1).
\end{equation}

We may strengthen \eqref{eq:resonance} to
\[
        \sum_{Z<p\le y}\frac{p^{-ilU+iv/\log y}}p=o(1)
                       \qquad(l\ne0,\ v\in\R\text{ fixed}).
\]
Indeed the same mean square estimate applies. Diagonalize
on rational $v$ and use the uniform derivative bound in $v$
from the preceding weighted prime sum. Then
\[
            \E_{\rm Haar} u_l e^{iv V_y}
                    \longrightarrow \frac1c\,\E e^{iv V/c}
                                                \qquad(l\ne0).
\]
For $p\le Z$ the first bound in \eqref{eq:resonance}
allows removal of $p^{-ilU}$ at total cost $o(1)$.
Since $\log Z/\log y\to1/c$, these primes give the
characteristic function at $v/c$. The larger primes
give $\exp(-\sum_{Z<p\le y}1/p+o(1))\to1/c$.
Consequently for $E_x=\ind_{V_y\le x}$ and fixed $x>0$,
\begin{equation}\label{eq:tilted}
  \E_{\rm Haar} E_x u_l\longrightarrow A_l(x),\qquad
 A_l(x)=\begin{cases}
          \Delta(x)&l=0,\\
          \Delta(cx)/c&l\ne0 .
         \end{cases}
\end{equation}
For example, truncate to a large compact interval and
approximate the cutoff by bounded continuous periodic
functions and their Fej\'er sums. The cost at the cutoff
and on the tail is bounded using the untilted law and
its continuity.

For products at distinct fixed shifts the mean over $J_X$
of the translated $E_x u_l$ tends to the product of the
corresponding limits in \eqref{eq:tilted}. First pass to
Haar by the general divisor expansion of
Section~\ref{sec:resonator}. Remove the primes up to a
fixed $W$ including all prime divisors of shift differences.
Their contribution to $V_y$ tends to zero in probability,
so the cutoff changes on a set of probability $o(1)$
by continuity. Their rotation tends to one in mean.
At each $p>W$ the joint valuation law differs in total
variation by $O_b(p^{-2})$ from the product law for $b$
shifts. Two divisibilities are incompatible for the
actual shifts, have probability $p^{-2}$ in the product
law, and valuations $\ge2$ cost $O_b(p^{-2})$ in either
law. The discrepancy summed over all $p>W$ is $O_b(1/W)$.
Let $W$ tend to infinity. Just as in \eqref{eq:centered},
this proves for every fixed $l$, including zero,
\begin{equation}\label{eq:tiltcenter}
             \cN_{s,H}\big((E_x(n)u_l(n)-A_l(x))n^{ilU}\big)=o(1).
\end{equation}

\subsection{A balanced sign from biased arcs}

Fix $0<m<1$, put $p_+=(1+m)/2$, and choose $x>0$ by
$\Delta(x)=1/(1+m)$. Let $g_M$ take signs on $M$ equal
arcs, with mean $m_M\to m$ and
$\sup_{l\ne0}|\widehat g_M(l)|\to0$. We construct the
arcs below. At fixed $M$ set
\begin{equation}\label{eq:biased}
       B_X(d)=\ind_{d\ge X/y^x}\big(1+g_M(d^{iU})\big)-1,\qquad
                         F(n)=B_X(R_y(n)).
\end{equation}
This uses only $d$, even though the more convenient
cutoff for analysis is $E_x(n)$. The two cutoffs differ
on $J_X$ only for $y^x<S_y(n)\le 2y^x$, a set of relative
size $o(1)$ by the divisor approximation and continuity of
$\Delta$. Thus, writing $a=\Delta(cx)/c$, we have
\begin{equation}\label{eq:biasedlocal}
    \cN_{s,H}\left(
       F(n)-[\Delta(x)(1+m_M)-1]
                       -a[g_M(n^{iU})-m_M]\right)=o(1).
\end{equation}
Indeed expand by Fej\'er means and apply \eqref{eq:tiltcenter}
mode by mode. The approximation errors again use the
equidistribution of both $R_y(n)^{iU}$ and $n^{iU}$.

We check the global norms \eqref{eq:signglobal} separately.
At each nonzero index Lemma~\ref{lem:oscillation} permits
the amplitude $E_x u_l$. As before at most one such index
can survive, at cost $\sup_{l\ne0}|\widehat g_M(l)|$.
The constant mode is
\[
             (1+m_M)(E_x-\Delta(x))+\Delta(x)(1+m_M)-1 .
\]
For its centered part use Lemma~\ref{lem:oscillation}
with $l=0$ if $R_*\to\infty$. On a subsequence with
$R_*$ bounded, the phase up to a constant is uniformly
Lipschitz in $n/X$ by \eqref{eq:movetaylor}. Approximate
its exponential uniformly by a bounded sum of linear
phases at fixed accuracy. For an interval cutoff first
smooth the ends at small fixed relative cost, then
approximate in the same way. Classes have an exact Fourier
expansion. By \eqref{eq:tiltcenter} the centered part
has vanishing global norms at every order, using $J_X$
itself in the local maximum. Linear phases preserve these
norms at orders at least two, and one may first dominate
order one by a constant times order two as in
Section~\ref{sec:ingredients}. The approximation costs
are controlled by \eqref{eq:means}. These two subsequence
cases exhaust the possibilities for the centered part.
Thus after taking the upper limit in $X$ and then the
approximation rank to infinity, the global bounds cost
at most
\[
             |\Delta(x)(1+m_M)-1|+\sup_{l\ne0}|\widehat g_M(l)|,
\]
which tends to zero as $M\to\infty$.

\subsection{Where the gain occurs}

First choose the arc signs independently with probability
$p_+$ of plus. One can realize a sequence with the
required Fourier bounds and limiting frequencies of each
fixed finite pattern equal to its product probability.
Indeed each nonconstant discrete Fourier sum after
centering has size $O(\sqrt{M\log M})$ simultaneously
with probability tending to one, by the exponential
inequality for sums of independent bounded variables in
the two coordinates and a union bound over the $M$
frequencies. Integrating over an arc supplies $1/M$ and
annihilates all nonzero multiples of $M$. Pattern counts
divided by $M$ have variance $O_b(1/M)$ at length $b$,
since only overlapping occurrences contribute. Take
successively larger finite lists, retaining one
realization at each sufficiently large $M$.

On the interval of integers corresponding to an entire
arc of $n^{iU}$, the function $g_M(n^{iU})-m$ is constant
of modulus $1-m$ or $1+m$. At fixed $M$ the lengths
are $\asymp X/(MU)$, hence much greater than $H$.
Lengths of a fixed number of neighboring arcs have
ratios $1+o(1)$ by the logarithmic parametrization and
$U\to\infty$. Boundary arcs cost $o(1)$ in relative mass.
Thus choosing the same arc gives the mean lower bound
$p_+(1-m)+(1-p_+)(1+m)=1-m^2$ in the iterated limit.
But when a positive arc follows a negative arc, a fraction
$\alpha=\min(1,C_0)$ of the positive arc, up to $o(1)$,
can take the preceding negative one and gain $2m$.
The limiting frequency of this pattern is $p_+(1-p_+)$.
The weights of the arcs in the integer average follow
from equidistribution at fixed $M$.
Hence by \eqref{eq:biasedlocal}, taking $M=M(X)\to\infty$
sufficiently slowly,
\begin{equation}\label{eq:boost}
    \liminf\cN_{s,H}(F)\ \ge\
          \frac{\Delta(cx)}c(1-m^2)(1+\alpha m/2).
\end{equation}
As $m\downarrow0$, $1-\Delta(x)=m/(1+m)$ and
$\Delta(cx)=1-o(m)$ by \eqref{eq:tailratio}.
This proves \eqref{eq:gain} for sufficiently small fixed
$m>0$ depending only on $c,C_0$.

To obtain the two more specific conclusions, take
$m=1-2/r$ with $r>2$ integral, $M$ divisible by $r$.
In each consecutive group of $r$ arcs choose one negative
arc uniformly and independently of the other groups, with
all remaining arcs positive. The same Fourier estimate
holds since at each frequency the centered sums over
the groups are independent, uniformly bounded for fixed
$r$, and the expected signs are constant. We have
$m_M=m$. For $C_0\ge r$, every point outside the two
boundary groups can take the negative arc in its group,
since its distance is at most $r-1+o(1)$ times that
arc's length. This gives
\begin{equation}\label{eq:groups}
          \liminf\cN_{s,H}(F)\ge
                              (1+m)\frac{\Delta(cx)}c .
\end{equation}
If $1-1/r\ge ce^\gamma/2$, then $x=e^\gamma/(1+m)$
and $cx\le1$ by \eqref{eq:dickmanfirst}. The bound is
one. Finally take $r$ large fixed and then $c$ sufficiently
large to get the constant $2-\epsilon$ by $\Delta(cx)\to1$.
All diagonals here may include every fixed order and
all the global tests as in Theorem~\ref{thm:signs}.
This proves Theorem~\ref{thm:bias}.

\section{A linear class for the inverse argument}\label{sec:averages}

We now turn to the positive results. In
Sections~\ref{sec:averages}--\ref{sec:band} we first assume
\begin{equation}\label{eq:length}
                        Q\to\infty,\qquad \fast HQ .
\end{equation}
We explain first what is needed of multiplicativity.
If a prime $p$ divides $n$ just once, the contribution of
$p$ in \eqref{eq:site} for $p\le y$ can be separated
from the contribution of $n/p$. We will use the resulting
sums as approximants, in a class stable under subtraction.
This matters when the array itself has a contribution on
integers with no prime in our chosen range.

Fix $\kappa>2$, sufficiently large and absolute when $s\ge2$.
The extra lower bounds in this case are precisely that
$\kappa$ be strictly larger than the absolute prime exponents
in \cite[Theorems A.14 and A.17]{Vhex}. We use the notation
$\cP_P=[P,2P)\cap\{\text{primes}\}$, $N_P=|\cP_P|$,
$V_P=\sum_{p\in\cP_P}1/p$. A typical approximant is
\begin{equation}\label{eq:atom}
 K(n)=\frac{\pi(n)}{V_P}
      \sum_{\substack{p\in\cP_P\\p\mid n}}w(p)r(n/p),
             \qquad (\log Q)^\kappa\le P\le(\log Q)^C ,
\end{equation}
where $\pi$ is periodic, and $|\pi|,|w|,|r|\le1$.
The letter $\pi$ in \eqref{eq:atom} denotes a weight.
Only the primes in this one interval are used.

We say that a uniformly bounded array $G$ on $J_X$ has
property $\cL_\kappa$ if, for every fixed $\epsilon>0$
and all sufficiently large $X$, one can arrange
\begin{equation}\label{eq:linear}
      \left\|G-\sum_\nu a_\nu K_\nu\right\|_2\le\epsilon,\qquad
                   \sum_\nu |a_\nu|\le C_\epsilon,
\end{equation}
where $C$ and the periods in \eqref{eq:atom} may be
bounded in terms of $\epsilon$ as well as the given family.
The sums are finite, with no bound on the number of terms.
Individual $K_\nu$ need not be bounded uniformly. This property
is stable under fixed linear combinations and multiplication
by bounded periodic weights of bounded period. It is closed
under approximation in $\limsup_X\|\cdot\|_2$ among uniformly
bounded arrays, by two successive approximations.

We call a sequence of functions
\begin{equation}\label{eq:mode}
                  M(n)=e(an/m)n^{it},
          \qquad a,m\in\Z,\quad 1\le m\ll1,\quad |t|\ll Q^s
\end{equation}
a mode of order $s$. The implied constants may be arbitrary
but fixed. Finite products and conjugates are again modes.
Vanishing of $\ip{G}{M}$ for every such sequence is
equivalent to the detector bounds by finite Fourier inversion
and selection of maxima.

\begin{prop}[Detection for sums over a prime]\label{prop:linear}
Suppose \eqref{eq:length} and GRH hold. If $G$ has
property $\cL_\kappa$ and $\ip{G}{M}=o(1)$ for every
mode of order $s$, then $\cN_{s,H}(G)=o(1)$.
At $s=1$ only RH for $\zeta$ is required and every
$\kappa>2$ is allowed. At that order it suffices to
test $M(n)=n^{it}$ alone.
\end{prop}

\subsect{Examples}
Every mode satisfies $\cL_\kappa$, even with the height
bound dropped. Indeed take all full dyadic prime intervals
in $[(\log Q)^\kappa,(\log Q)^C]$ and denote their
union by $\cP$. Write $V=\sum_{p\in\cP}1/p$,
$\nu(n)=\sum_{p\in\cP}\ind_{p\mid n}$. Mertens and a
count of multiples give
\begin{equation}\label{eq:mark}
   V=\log(C/\kappa)+o(1),\qquad
              \|\nu/V-1\|_2^2\le 1/V+o(1).
\end{equation}
The error from counting pairs of primes is
$O((\log Q)^{2C}/X)$ before division by $V^2$.
With $w(p)=p^{it}$, $r(u)=u^{it}$ and $\pi(n)=e(an/m)$,
the average of \eqref{eq:atom} with weights $V_P/V$
is $M\nu/V$. Choose $C$ sufficiently large.

Similarly if $\fast yQ$, the array \eqref{eq:site}
has $\cL_\kappa$. Take $w(p)=f(p)$, $r(u)=F(u)$, $\pi=1$.
The difference from $F\nu/V$ is bounded by
$(2/V)\sum_{p\in\cP}\ind_{p^2\mid n}$. Its $L^2$ norm is
$o(1)$ by counting single and paired square divisibilities,
using $\sum_{p\in\cP}p^{-2}=o(1)$. All the primes are
eventually $\le y$. This proves the desired implication
of Theorem~\ref{thm:detect} under \eqref{eq:length} once
Proposition~\ref{prop:linear} is proved, also with $\psi$,
since $\ov\psi M$ is a bounded sum of modes.

\subsect{The two roles of the approximation}
We will first extract many correlated short intervals
with a common logarithmic phase. Only one term from
\eqref{eq:linear} is needed each time a graph is formed,
and a different term may be chosen at the next stage of the
dimension reduction. In the subsequent frequency estimate
we use all terms, paying their total coefficient cost once.
In particular, a lower bound on any single coefficient of
the approximating sum is unnecessary.

\section{A graph at the scale of the number of blocks}\label{sec:graph}

Our goal now is to remove all but a common logarithm
from the block tests. We give the details of the use of
\cite[Section A.34]{Vhex}, since both the allowed lengths
and the required height bound are important. Call a
quantity bounded below by a fixed positive constant large
when the normalization is specified.

\begin{prop}\label{prop:blocks}
Assume the hypotheses on $Q,H,\kappa,G$ and zeros of
Proposition~\ref{prop:linear}, without the vanishing
assumption. If $\cN_{s,H}(G)\gg1$, there are $\gg Q$
disjoint intervals $I\subset J_X$ of lengths $\asymp H$,
a common class $b\bmod m$ with $m\ll1$, and a single
$|\tau|\ll Q^s$ such that on every one of the intervals
\begin{equation}\label{eq:blocktwist}
        \left|\sum_{\substack{n\in I\\n\equiv b\bmod m}}
                                     G(n)n^{-i\tau}\right|\gg H .
\end{equation}
For $s=1$ this step needs no hypothesis on zeros.
\end{prop}

\subsection{Selecting tests of the correct degree}

Normalize $G$ by a constant so that $|G|\le1$.
By \eqref{eq:short}, for $h_0=\lfloor\eta H\rfloor$ with
sufficiently small fixed $\eta>0$, there are $\gg X$ starts
of length $h_0$ blocks in $J_X$ with large $U^s$ norm.
Put $h=100h_0$, $Y=X/h\asymp Q$. Greedy selection gives
$\gg Y$ of these starts $hx$, with $x$ in a $1$-separated
subset $\cA\subset[Y,2Y)$. We can discard the bounded
number of selected starts within $h$ of the ends.
At order one this proves \eqref{eq:blocktwist} with $\tau=0$,
$m=1$. Henceforth let $d=s-1\ge1$.

At each selected vertex there is a test
\begin{equation}\label{eq:niltest}
 A_x(n)=\ind_{I_x}(n)\psi_x(n)F_x(g_x(n)\Gamma),
            \qquad I_x\subset[hx,hx+h_0]
\end{equation}
with $|\sum G(n) A_x(n)|\gg h$, with $|\psi_x|,|F_x|\le1$
and $\psi_x$ of bounded period. Here $G_{\rm nil}/\Gamma$
is a filtered nilmanifold with $G_{\rm nil}$ connected
simply connected nilpotent, $\Gamma$ a lattice, the rational
filtration of degree at most $d$, and $g_x$ a polynomial
sequence for this filtration. We use $G_0=G_1=G_{\rm nil}$
and $G_{d+1}=\{1\}$. Dimension, rationality of an adapted
Mal'cev basis and Lipschitz norm of $F_x$ are bounded.
We use the conventions of \cite[Sections 2--3]{LSS}.
Initially $\psi_x=1$ and $I_x$ is the chosen block.

For $s=2$ the test is a linear phase, by Parseval and the
fourth moment of the Fourier coefficients of the zero
extension. For $s\ge3$ we need the Gowers inverse theorem
of Green, Tao and Ziegler \cite{GTZ}. We use the statement
in \cite[Theorem 1.2]{LSS}
with their order parameter equal to $d$, after translating
the interval. We need only fixed complexity at fixed
correlation. The polynomial sequence is translated back,
and the observable can be conjugated or rescaled by
a bounded factor. We keep the interval and period in
\eqref{eq:niltest} to allow later restrictions. At fixed
complexity we can take one group, lattice and filtration
on $\gg Y$ vertices. The bounded rational structure constants
in the ordered bases give finitely many models, with the
lattice specified by integral Mal'cev coordinates and the
filtration by the adapted tails. We make no common choice
of $F_x$.

\subsection{How to obtain a comparison after any restriction}

Suppose on $\gg Y$ vertices tests of the form
\eqref{eq:niltest} have retained large correlation, possibly
with new fixed bounds. Multiply each by a unit constant
to align the correlations and write $A=\sum_x A_x$,
zero off the chosen intervals. Then $|A|\le1$ and
$|\sum_n G(n)A(n)|\gg X$. Use \eqref{eq:linear} with error
sufficiently small compared with this lower bound. Some
term \eqref{eq:atom} satisfies
\[
         \left|\sum_{p\in\cP_P}\sum_u
                 w(p)r(u)\pi(pu)A(pu)\right|\gg XV_P .
\]
Split $p,u$ into classes modulo the period of $\pi$.
Retain one pair and absorb its indicators into $w,r$.
Cauchy--Schwarz in $u$, with $V_P\asymp N_P/P$, gives
\begin{equation}\label{eq:graphmass}
    \sum_{u\asymp X/P}\left|\sum_{p\in\cP_P}w(p)A(pu)\right|^2
                                      \gg (X/P)N_P^2 .
\end{equation}
Here we take the full range $X/(2P)\le u\le2X/P$.

After expansion, take absolute values only after summing
on each intersection of the support intervals of
$A_x(qu)$ and $A_z(pu)$. For a given $x,p,q$ there is at
most one $z$ giving an intersection, since
$|px-qz|\le P/10$ by $h=100h_0$. The length is at most
$h_0/P+1$. We obtain a symmetric set of edges $(x,z,p,q)$,
closed under $(z,x,q,p)$, with
\begin{align}
 |E|&\gg Y N_P^2,\qquad |px-qz|\le P/10,                \label{eq:edges}\\
 \left|\sum_u A_x(qu)\ov{A_z(pu)}\right|&\gg h/P
                                            \quad\text{on }E .      \label{eq:overlap}
\end{align}
Indeed there are $O(Y N_P^2)$ possible intersections,
so those below a small fixed multiple of $h/P$ cannot
account for \eqref{eq:graphmass}. Loops have $p=q$ by
location and can be removed. The weights $w$ have disappeared.
A prescribed bounded number of forbidden input labels
per vertex costs only $O(Y N_P)$ edges.

The scale restrictions hold at \emph{every} such selection:
for any fixed $a>0$,
\begin{equation}\label{eq:polylogs}
     (\log Y)^{\kappa'}\le P\le(\log Y)^{C'},\qquad
                            P^a=o(\min(Y,h)).
\end{equation}
Here $\kappa'<\kappa$ is fixed above the two prime exponents
and $C'$ may be enlarged at each application. This follows
from \eqref{eq:length} and $Y\asymp Q$. Even if the
correlation is decreased a fixed number of times, the
exponents in the upper bound and the constants remain fixed.

\subsection{Two synchronization inputs}

For clarity, the prime scale named $Q$ in
\cite[Parts A.V--A.VI]{Vhex} is our $P$. We use the
following fixed-parameter versions on $\cA$ and $E$
as in \eqref{eq:edges}; a further restriction of comparable
edge count is allowed.

\subsect{Scalar phases}
Let $P_x$ be real polynomials of degree at most $d$.
Take an integer $m_e$ nearest $hx/q$ on each edge.
Suppose for a common bounded positive integer $b_0$ that
for $1\le j\le d$
\begin{equation}\label{eq:edgecoeff}
 \big\|[u^j]\, b_0\big(P_x(q(m_e+u))-P_z(p(m_e+u))\big)
                              \big\|_{\R/\Z}\ll (P/h)^j .
\end{equation}
Here $[u^j]$ denotes coefficient extraction and
$\|\cdot\|_{\R/\Z}$ the distance to an integer. By
\cite[Theorem A.14, p.~68]{Vhex} on $\gg Y$ vertices
\begin{equation}\label{eq:synchronized}
       P_x(t)=c_x+R_x(t)+T_0\log(t/(hx))+S_x(t),
                         \qquad |T_0|\ll Y^{d+1},
\end{equation}
where $T_0$ is common, $R_x$ has bounded denominator
and degree, and $S_x$ has bounded total variation on
$|t-hx|\le h$. Indeed take a small fixed density parameter
and a fixed error bound in that theorem. The condition
$h\ge P^5 E_0$ for that bound $E_0$ and the lower density
condition follow from \eqref{eq:polylogs}. A vertex has
at most $N_P^2$ edges, so the retained edge count gives
the required vertex count.

\subsect{Two-step comparisons}
Consider polynomial coordinates $g_x(t)=(v_x(t),w_x(t))$
on $\R^r\times\R$ with product
\[
       (v,w)(v',w')=(v+v',w+w'+B_0(v,v'))
\]
for a fixed nonzero integral alternating form $B_0$.
Suppose on the edges
\begin{equation}\label{eq:groupedge}
           g_x(qt)=\epsilon_e(t)g_z(pt)\gamma_e(t).
\end{equation}
All coordinate polynomials have bounded degree. The
coordinates of $\epsilon_e$ are bounded on
$|t-hx/q|\le h/P$ and those of $\gamma_e$ have rational
coefficients of common bounded denominator. Use the inverse
comparison in the reverse direction. We claim that for
some common nonzero bounded $\ell\in\Z^r$, on $\gg Y$
vertices,
\begin{equation}\label{eq:horizontal}
  \ell\cdot v_x(t)=R_x(t)+O(1)\quad (|t-hx|\le h),
\end{equation}
with rational polynomials of bounded degree and denominator.
There is no restriction $h\le Y$ in this claim.

For $h\le Y$ this is
\cite[Theorem A.17, pp.~79--80]{Vhex}. Its parameter
controlling the data and inverse density is fixed, so is
at most $N_P^{c'}$ eventually for any $c'>0$. The lower
length bound $P^{20}\le h$ holds by \eqref{eq:polylogs}.
For $h>Y$ put $D_1=\lceil 2h/Y\rceil$. For each integer
$a\in[D_1,2D_1)$ use $g_x(at)$ on the \emph{same graph},
at length $h/a$. This length is between $Y/6$ and $Y$,
and exceeds $P^{20}$ eventually. The smooth and rational
bounds in \eqref{eq:groupedge} persist by integer substitution.
The theorem now gives the conclusion for each $a$ separately.

There are boundedly many choices of $\ell$. By counting
pairs there is one such $\ell$ and a set of $\gg Y$ vertices
each with $\gg D_1$ successful $a$. At one of these vertices
write $F(t)=\ell\cdot v_x(t)$ and $I=[hx-h,hx+h]$. We know
\[
            F(at)=R_a(t)+O(1)\qquad (at\in I)
\]
for those $a$, with denominators dividing a common bounded
integer $b$. If $F$ has degree $j$, all higher coefficients
of $R_a$ vanish eventually. Indeed by interpolation the
highest one is $O((D_1/h)^i)$ at order $i>j$, and its
denominator is bounded. Descend to $j$. For $j\ge1$ let
$\alpha$ be the leading coefficient of $F$.
The same interpolation gives
\[
           \|b\alpha a^j\|_{\R/\Z}\ll(D_1/h)^j .
\]
By \cite[Lemma 4.5]{GT} on $[1,2D_1]$ this implies
$\|c b\alpha\|_{\R/\Z}\ll h^{-j}$ for a bounded positive
integer $c$. The target interval shrinks at fixed density,
and a factor $j!$ in $c$ converts from binomial coefficients.
For bounded $D_1$ one good $a$ suffices directly.

Write $\alpha=\lambda+\theta$ with $\lambda$ of bounded
denominator and $|\theta|\ll h^{-j}$. Subtract
\[
                      \lambda t^j+\theta(t-hx)^j
\]
from $F(t)$. The first term preserves bounded denominators
under all the dilations, the second is bounded on $I$ and
the degree has fallen. Continue with the same successful
$a$, rounding the final constant to an integer. This gives
\eqref{eq:horizontal}. Centering the small error at $hx$
prevents growth with $Y$ in this descent.

\section{Keeping the degree through the reduction}\label{sec:coherence}

We finish the proof of Proposition~\ref{prop:blocks}. In the
reduction of \cite[Section A.34, pp.~94--97]{Vhex} it
suffices for several purposes to retain a bounded degree.
For \eqref{eq:synchronized} we need degree at most $s-1$
even after passing to smaller groups. We distinguish the
original vertex polynomials from auxiliary polynomials
used only to compare an edge.

\subsection{A horizontal relation lowers dimension}

Write $G'$ for the current nilpotent group at a vertex
and $\mathfrak g_i$ for the Lie algebras of the filtration
terms. We use exponential coordinates. For a polynomial
sequence of degree at most $d$ for this filtration, the
coefficient of $t^i$ in $\log g_x(t)$ belongs to $\mathfrak g_i$
for $i\ge1$. Conversely this coefficient condition suffices.
For instance, by the polynomial Taylor expansion in binomial
powers with the $i$-th element in $G_i$, the forward implication
follows from the finite Baker--Campbell--Hausdorff formula
and $[\mathfrak g_i,\mathfrak g_j]\subset\mathfrak g_{i+j}$.
Conversely each $\exp(t^i V)$ with $V\in\mathfrak g_i$
is polynomial. One can multiply these one-parameter factors
and correct the errors in successive commutator layers,
since every bracket of weight indices totaling $j$ belongs
to $\mathfrak g_j$ and each successive correction lies one
layer deeper in the lower central series. Constant factors
act by filtration-preserving conjugation. Equivalently these
are the coordinate rules for polynomial sequences in
\cite[Section 6 and Appendix A]{GT}. Quotients use the
projected filtration, and rational subgroups the intersections.

Suppose on $\gg Y$ vertices some nonzero rational horizontal
linear form $\xi$ of bounded height satisfies
\begin{equation}\label{eq:relation}
   \xi(\log g_x(t))=R_x(t)+O(1)\qquad (|t-hx|\le h)
\end{equation}
with bounded degree and denominators. Horizontal means
that $\xi$ annihilates all brackets. Pass to a common
$\xi$ by finiteness. Choose $i$ maximal with
$\xi(\mathfrak g_i)\ne0$ and choose a rational
$V\in\mathfrak g_i$ of bounded height with $\xi(V)=1$,
by linear algebra on the fixed rational data. The left
side has degree $\le i$. So eventually does $R_x$, by
interpolation as in Section~\ref{sec:graph}. Now write
\begin{align}
 g_x(t)&=\epsilon_x(t)g'_x(t)\exp(R_x(t)V),\notag\\
 \epsilon_x(t)&=\exp\big((\xi(\log g_x(t))-R_x(t))V\big).
                                                              \label{eq:reduce}
\end{align}
Both outer factors respect the \emph{same filtration}.
This is the reason for choosing $V$ in the last possible
layer. The polynomial $g'_x$ lies in the proper normal
rational subgroup $\exp(\ker\xi)$ by horizontality.

The first factor can be frozen to arbitrary fixed accuracy
on boundedly many subintervals by interpolation and the
bounded coordinates there. The right factor modulo
$\Gamma$ has bounded period. Indeed in rational coordinates
integer substitution into a polynomial of bounded denominator
gives only a bounded denominator, and a sufficiently divisible
fixed step clears the denominators in the group difference.
The same observation applies to rational polynomial factors
below. On a class take a bounded rational representative $y_0$
of the right coset. For the frozen $\epsilon$ the test is
then read as
\[
             F_x\big(\epsilon y_0(y_0^{-1}g'_x(t)y_0)\Gamma\big).
\]
The conjugated polynomial still respects the induced filtration,
since $[G',G_i]\subset G_{i+1}$ and the subgroup is normal.
The observable on the subgroup modulo its intersection with
$\Gamma$ has bounded Lipschitz norm. These rational basis,
period and metric facts are the fixed-bound case of
\cite[Section A.34, pp.~95--96]{Vhex} and
\cite[Appendix A]{GT}; only finitely many rational subgroups
and representatives in the chosen bounded ranges occur.
The freezing error is uniform because the space is compact
and the small left translations are uniformly close to the
identity there. At each retained vertex choose an interval
piece and class preserving a lower bound, paying a fixed
factor. We have reached smaller dimension at degree $\le d$
on $\gg Y$ vertices. This procedure uses the correlation
with $G$ itself.

\subsection{Forcing the relation in the nonabelian case}

We detail the edge argument to indicate where a larger
auxiliary degree is harmless. All constants below are fixed.
We work on a subsequence on which the tests have a common
rational model. If the group is nonabelian, decompose each
observable under its central torus. Convolution with Fej\'er
kernels in these torus variables at fixed sufficiently high
rank gives uniform error smaller than the correlation
threshold by the Lipschitz bound. Choose a central character
per vertex retaining large correlation and then one common
character on $\gg Y$ vertices. Each selected component is
bounded and Lipschitz with fixed bounds. A positive-dimensional
connected kernel allows descent to its quotient with the
projected filtration. We may therefore assume a one-dimensional
center and a nonzero common vertical character.

Construct \eqref{eq:edges}--\eqref{eq:overlap} for these
tests. We recall the subdirect product argument of
\cite[Section A.34]{Vhex}. Its purpose is to obtain
\eqref{eq:relation}, or comparisons \eqref{eq:groupedge}
which will give that relation. Whenever a bounded-height
horizontal form on an input $g_x(qt)$ has a rational
approximation of bounded denominator and bounded error
on $|t-hx/q|\le h/P$, call $q$ exceptional at $x$ for
these fixed bounds.

\subsect{Why only finitely many labels need be removed}
Two distinct such primes $q,q'$ for the same horizontal
form force \eqref{eq:relation} at $x$. By interpolation,
both approximations give a rational polynomial in the
original variable, of bounded error on $|t-hx|\le h$.
Their leading coefficients of degree $j\ge1$ are rationals
with denominators dividing $b q^j$ and $b(q')^j$ for
a fixed $b$, and differ by $O(h^{-j})$. They agree by
\eqref{eq:polylogs}, hence have denominator dividing $b$.
Subtract the common top term and repeat on their difference,
rounding a constant at the end. Thus one gets bounded
denominator at the original vertex, with no residual prime
in it. If \eqref{eq:relation} does not hold on a positive
proportion even after extraction, remove the $o(Y)$ vertices
where it holds at the bounds needed and the bounded number
of exceptional input labels per remaining vertex. This
costs $o(Y N_P^2)$ edges. The bounds needed in this step
can be specified from the following finite argument.

\subsect{A connected subgroup on an edge}
Factor
\[
      (g_x(qt),g_z(pt))=U(t)h_*(t)V_*(t)
\]
where $U$ has bounded coordinates on $|t-hx/q|\le h/P$,
$V_*$ has bounded rational denominator, and $h_*$
takes values in a connected rational subgroup $K$
of $(G')^2$ of bounded height. All are polynomial in
logarithmic coordinates with bounded degree. Start with
the whole product and trivial outer factors. A proper
projection of $K$ gives an excluded exceptional label.
Indeed a subalgebra surjecting onto the abelianization of
a nilpotent algebra is the whole algebra, by successive
brackets. Thus a nonzero rational horizontal form of
bounded height annihilates the projection. Applied to the
factorization it gives precisely the forbidden approximation.
The displacement of the two cofactor interval centers
is at most $h/(10P)$, so bounded extrapolation is allowed.

With both projections onto, any nontrivial kernel gives
a nonzero ideal in the other factor and thus a one-sided
central direction, by taking brackets to the last nonzero
stage. As the center is one dimensional, $K$ contains
that full one-sided center. The following step reduces $K$.
Split the overlap in \eqref{eq:overlap} by the periods
and by the right factor $V_*\Gamma^2$, and freeze $U$ on
a bounded subdivision. By interpolation we can make the
error smaller than a fixed fraction of the original lower
bound before selecting a piece. A progression of step
$O(1)$ and length $\gg h/P$ retains large correlation.
For the chosen representative $y_0$ of the right factor,
the resulting observable on
$K/(K\cap y_0\Gamma^2 y_0^{-1})$ has Haar mean zero by
the one-sided center and the nonzero character. The
left translation commutes with that center.

The quantitative Leibman theorem \cite[Theorem 2.9]{GT}
now gives a nonzero horizontal character on $K$ with
bounded frequency and bounded smoothness norm on the
progression. Here use the lower central filtration with
each positive layer repeated a number of times equal
to a positive bound for the logarithmic degree, and an
adapted rational basis for the indicated lattice, as in
\cite[p.~96]{Vhex}. We only invoke the single-variable
criterion. For the multiparameter issue see \cite{GTerr}.
In real coordinates the conclusion says that the horizontal
polynomial is rational of bounded denominator plus a
polynomial bounded on the cofactor interval. Indeed, on
the progression subtract integral binomial coefficients
at positive orders, leaving coefficients $O((P/h)^j)$
at order $j$, and round the constant. Undo the bounded step
and interpolate from the retained length. Use the
factor removal \eqref{eq:reduce} inside $K$ and multiply
the new outer factors into $U,V_*$. This decreases the
dimension of $K$, retaining all the asserted bounds with
new fixed constants.

At each stage use the original edge correlation for the
new factorization. In at most $2\dim G'$ steps either a
proper projection occurs or both projections are isomorphisms.
All data bounds needed to exclude proper projections depend
only on the starting edge test and correlation bounds,
by this finite recursion. Thus the exclusion above requires
no choice depending on its own accuracy.

\subsect{From an automorphism to the two-step quotient}
In the latter case $K$ is the graph of a rational automorphism
$\varphi$ of bounded height by linear algebra. The comparison is
\[
 g_x(qt)=U_1(t)\varphi(U_2(t)^{-1})\,
                \varphi(g_z(pt))\,\varphi(V_{*,2}(t)^{-1})V_{*,1}(t).
\]
Keep a common automorphism and common denominator on
$\gg Y N_P^2$ directed edges. A random bipartition keeps
a fixed fraction directed from the left part to the right
since there are no loops. Replace the vertex polynomial
on the right by its image under $\varphi$ and symmetrize
by inversion. This change is for the comparisons only.

Write $\mathfrak l$ for the Lie algebra of $G'$ and
$\mathfrak l^{(2)}=[\mathfrak l,\mathfrak l]$,
$\mathfrak l^{(3)}=[\mathfrak l,\mathfrak l^{(2)}]$.
Project onto a two-step quotient retaining the full
abelianization and one nonzero coordinate of
$\mathfrak l^{(2)}/\mathfrak l^{(3)}$, which is nonzero
by nilpotence and noncommutativity. A rational splitting
and rescaling the central coordinate give the group law
of \eqref{eq:groupedge} with the alternating form given
by half the projected bracket, scaled to be integral.
All auxiliary degrees remain bounded. Apply
\eqref{eq:horizontal} and retain a side with $\gg Y$
successful vertices. Pulling back the nonzero form,
including through $\varphi$ on the right, gives
\eqref{eq:relation} on the \emph{original} polynomials.
Thus a dimension reduction is available as asserted.

\subsection{The last torus}

Repeat at smaller dimension, rebuilding the graph from
$G$ whenever needed. A zero-dimensional test leaves only
periodic weights and intervals, so take $\tau=0$.
On an abelian group use Fej\'er approximation on the torus
and select one frequency at each vertex before forming
the graph. The resulting phases $e(P_x(t))$ have degree
at most $d$. For \eqref{eq:overlap} retain a progression
of the combined periods. The single-variable criterion
\cite[Theorem 2.9]{GT} on the circle gives, as above, a
rational polynomial plus one of bounded size on the full
cofactor interval for $P_x(qt)-P_z(pt)$. Translation
to $m_e$ preserves the denominator. Interpolation of
the bounded part gives \eqref{eq:edgecoeff} after clearing
a common fixed denominator.

By \eqref{eq:synchronized} a common $T_0\ll Y^{d+1}$ in
absolute value now suffices. On each retained vertex the
rational phase has bounded period. The remaining exponential
of the error has bounded total variation. Splitting into
classes and applying partial summation gives a subinterval
with a large sum of $G(n)n^{-i\tau}$ in a class, with
$\tau=-2\pi T_0$. Retain the same class and modulus on
$\gg Y$ vertices. The lower bound forces lengths $\gg h$.
Since $d+1=s$ and $Y\asymp Q$, this proves
Proposition~\ref{prop:blocks}.

\section{From many block sums to one Mellin frequency}\label{sec:band}

A different unit scalar on each block may align the sums
in \eqref{eq:blocktwist}. The remaining problem is to
eliminate these scalars at a cost of only $O(Q)$ in the
height. We use a circle of length ten and write
$u_n=\log(n/X)$. For any $\tau\in\R$ and a fixed bounded
periodic weight $\pi_0$ of bounded period put
\[
       B_\tau(n)=G(n)n^{-i\tau}\pi_0(n),\qquad
       \widehat B_\tau(k)=\frac1X\sum_{n\in J_X}B_\tau(n)e(-ku_n/10).
\]

\begin{lem}[Concentration in a band]\label{lem:band}
Assume \eqref{eq:length}, RH for $\zeta$ and $\cL_\kappa$
for some $\kappa>2$. Fix $C_1>0$. For any $\epsilon>0$,
on any integer frequency interval $\mathcal I$ of length
at most $C_1 Q$, one can write
\begin{equation}\label{eq:decomp}
      \widehat B_\tau=U_1+U_2,\qquad
                \|U_1\|_{\ell^1(\mathcal I)}\ll_\epsilon 1,\qquad
                \|U_2\|_{\ell^2(\mathcal I)}\le\epsilon .
\end{equation}
These are counting norms. The bounds hold for all sufficiently
large $X$ uniformly in $\tau$ and the position of the band,
with the other data fixed.
\end{lem}

\begin{proof}
First we need the elementary large sieve bound
\begin{equation}\label{eq:largesieve}
 \sum_{k\in\mathcal I}\left|\frac1X\sum_{n\in J_X}
                   c(n)e(-ku_n/10)\right|^2
                                   \ll \frac1X\sum_{n\in J_X}|c(n)|^2 .
\end{equation}
Indeed the points on the circle are separated by $\gg1/X$.
By duality, bound the squares of a trigonometric polynomial
at the points by their averages on short disjoint intervals
plus the variation of its modulus squared. Translate the
band to start at zero without changing moduli. Parseval
and Cauchy--Schwarz bound the latter variation by a constant
times the band length times the integral of the square.
This proves \eqref{eq:largesieve}, also with $X$ replaced
by any comparable sampling scale $Z$ on a fixed compact
range of $n/Z$ with separated logarithms and
$|\mathcal I|\ll Z$.

Multiply $G$ first by $\rho(u_n)$ for a smooth function
supported in $(0,\log 2)$, bounded by one and equal to one
except near the ends. By \eqref{eq:largesieve} and boundedness
of $G$ the cost in $\ell^2$ can be made $\le\epsilon/4$.
Now make the substitution \eqref{eq:linear} with accuracy
sufficient for another cost $\le\epsilon/4$, keeping
$\rho$ in place. The order avoids needing a bound on any
individual approximant at the ends.

\subsect{Factoring one term}
In \eqref{eq:atom} write $n=pv$. Before inserting $\rho$
take independent ranges $p\in\cP_P$, $X/(2P)\le v\le 2X/P$.
Then $\log(pv/X)\in[-\log 2,\log4]$ and the periodic extension
of $\rho$ selects precisely the desired support. Split by
classes of $p,v$ modulo a common period of $\pi,\pi_0$.
Absorb their indicators in $w,r$ and keep the bounded scalar
from the periodic functions. Before multiplication by
$\rho$, the transform on this rectangle is the product
\begin{align*}
 D_1(k)&=\frac1{PV_P}\sum_{p\in\cP_P}
                  w(p)p^{-i\tau}e(-k\log(p/P)/10),\\
 D_2(k)&=\frac P X\sum_{X/(2P)\le v\le 2X/P}
                  r(v)v^{-i\tau}e(-k\log(vP/X)/10).
\end{align*}
The first factor is bounded. The second has $\ell^2$
norm $O(1)$ on any translate of $\mathcal I$ by
\eqref{eq:largesieve} at scale $X/P$, since $PQ=o(X)$.
Thus convolution with the absolutely summable Fourier
coefficients of $\rho$ is bounded in this same band norm.

\subsect{The prime factor}
For each fixed $\lambda>0$ we claim the uniform bound
\begin{equation}\label{eq:largecoeff}
          \sum_{\substack{k\in\mathcal I\\|D_1(k)|>\lambda}}
                                   |D_1(k)|^2\ll1
\end{equation}
for $X$ sufficiently large depending on $\lambda$.
Let $W\ge0$ be smooth, supported in $(1/2,3)$ and equal
to one on $[1,2]$. We use, uniformly for $|u|\ll Q$,
\begin{equation}\label{eq:smoothprime}
 \frac{\log P}P\sum_p W(p/P)(p/P)^{iu}
                         =\int_0^\infty W(v)v^{iu}\dd v+o(1).
\end{equation}
Here the exponent $\kappa>2$ suffices. Pass to the
von Mangoldt function at cost
$O(1/\log P+P^{-1/2}\log^2 P)$ by Chebyshev's estimate
and counting proper prime powers. For the resulting
sum use Mellin inversion with
$\widetilde W(z)=\int_0^\infty W(v)v^{z-1}\dd v$ and shift
the contour for
\[
   \frac{1}{2\pi i}\int_{\Re z=2}
       -\frac{\zeta'}{\zeta}(z-iu)P^{z-1-iu}\widetilde W(z)\dd z
\]
to $\Re z=1/2+\theta$, $0<\theta<1/2-1/\kappa$.
The pole at $1+iu$ gives the integral in \eqref{eq:smoothprime}.
By RH the logarithmic derivative there on the new line
is $O_\theta(\log(2+|u|+|\Im z|))$. Indeed the local
partial fraction formula and local zero count used in
\cite[Section A.20]{Vhex} have each zero at distance at
least the fixed $\theta$ here. Rapid decay gives error
$O_{\theta,W}(P^{-1/2+\theta}\log(2+Q))=o(1)$.
One can truncate at heights above $2|u|+2$ and let them
tend to infinity on each shift.

Give the primes mass $W(p/P)\log(P)/P$. The quantities
$D_1(k)$ are the inner products of a vector of bounded
norm with the functions $p\mapsto e(k\log(p/P)/10)$,
since $V_P\asymp1/\log P$ and the vector may be set to
zero outside the dyadic range. The Gram entries have
size
\[
                  O((1+|k-k'|)^{-2})+o(1)
\]
by \eqref{eq:smoothprime} and two integrations by parts.
Only differences of frequencies occur. On a subset of
$R$ large coefficients the absolute row sums are thus
$O(1)+o(1)R$. By duality,
\[
          R\lambda^2\le\sum_{\rm large}|D_1(k)|^2
                                   \ll 1+o(1)R .
\]
Absorb the last term at fixed $\lambda$ to bound $R$
and substitute back. This proves \eqref{eq:largecoeff}.

\subsect{Recombining the terms}
On $|D_1|\le\lambda$ the product has $\ell^2$ norm
$O(\lambda)$. The other part has bounded $\ell^1$ norm
by \eqref{eq:largecoeff} and Cauchy--Schwarz. These
estimates hold on every translate of $\mathcal I$ with
the same cut, hence also after convolution with the Fourier
coefficients of $\rho$ with their absolute sum as a factor.
Sum over classes and over \eqref{eq:linear}. Their costs
are fixed by the approximation already chosen. Choose
$\lambda$ small enough to keep the combined small part
within $\epsilon/2$. Adding the two earlier errors proves
\eqref{eq:decomp}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:linear}]
Assume a local lower bound on a subsequence. Use
Proposition~\ref{prop:blocks} and take $\pi_0$ to be the
common class indicator. Align the phases of the sums,
extending by zero elsewhere. We obtain a step function
$a$ on the circle of length ten with $O(Q)$ jumps,
$|a|\le1$, such that
\[
               \left|\frac1X\sum_{n\in J_X} B_\tau(n)a(u_n)\right|
                                                              \gg1 .
\]
Take $K=\lceil C_2 Q\rceil$ with $C_2$ sufficiently large
and convolve $a$ with a positive Jackson kernel of mass
one and degree $\le K$. The normalized square of a Fej\'er
kernel of order $\lfloor K/2\rfloor$ works, since it is
$O(K(1+K|u|)^{-4})$ on the centered period and has first
absolute moment $O(1/K)$. Counting sampled points within
the translation distance of each jump bounds the mean loss
by $O(Q/K+Q/X)$. Thus the lower bound persists.
By Parseval the sum of squares of the Fourier coefficients
of the approximation is at most one, so
\begin{equation}\label{eq:energy}
                       \sum_{|k|\le K}|\widehat B_\tau(k)|^2\gg1 .
\end{equation}
The same sum is $O(1)$ by \eqref{eq:largesieve}.
Pair \eqref{eq:decomp} with $\widehat B_\tau$ itself:
\[
              1\ll\|\widehat B_\tau\|_\infty\|U_1\|_1+O(\epsilon).
\]
For sufficiently small fixed $\epsilon$ one coefficient
is large. Its height is $\tau+2\pi k/10$, which differs
from $\tau$ by $O(Q)$ and is therefore $O(Q^s)$ in
absolute value. This contradicts the hypothesis on modes.
\end{proof}

\subsect{When only a fixed range of primes is used}
At order one $\tau=0$ and the class can be the entire
interval in Proposition~\ref{prop:blocks}. Thus it suffices
to use pure powers $n^{it}$ as tests in this case.

For later use record also the following variant for $s\ge2$.
If the exponent bound $C$ in \eqref{eq:atom} can be kept
fixed in all approximations, then Proposition~\ref{prop:linear}
holds for $Q\to\infty$ under the weaker assumption
\begin{equation}\label{eq:fixedlength}
       (\log Q)^{d' C}=o(H),\qquad
             d'=5\ (s=2),\qquad d'=20\ (s\ge3).
\end{equation}
Indeed \eqref{eq:graphmass} needs $P=o(h)$.
The scalar criterion needs $P^5=o(h)$, which suffices
for $s=2$ since the original tests can be taken linear.
For higher orders the two-step theorem needs $P^{20}\le h$.
The comparison of two coprime input labels in
Section~\ref{sec:coherence} only needs $P^2=o(h)$, by
the displayed denominator argument there at each degree.
Thus \eqref{eq:polylogs} was used in the length variable
only through these powers. All fixed powers $P^a$ remain
$o(Y)$ in the number of blocks. The band step requires
$PQ=o(X)$, also covered by \eqref{eq:fixedlength}.

\section{The band estimate when the window is shorter than a prime}\label{sec:layers}

We now remove the length restriction from the band step
for a specific part of \eqref{eq:site}. This will give
Theorem~\ref{thm:size} at order one for every $H\to\infty$.
The obstruction to the argument of Section~\ref{sec:band}
is precise. If $P>H$, the cofactor has length about $X/P$,
shorter than the width $Q$ of the frequency band, and
the elementary large sieve can cost a factor $P/H$ in
the sum of squares. We will first move the estimate
to a product of length at least $X$. On the frequencies
where this fails to give a saving, we can afford to use
the original cofactor alone because there are so few of
them.

\begin{prop}\label{prop:shortband}
Assume RH for $\zeta$, $Q\to\infty$ and $H\to\infty$.
Fix $2<\kappa<C$. Let $\cP_*$ be the union of the full
dyadic prime intervals in $[(\log Q)^\kappa,(\log Q)^C]$,
and put $W=\ind_{\nu_*=0}$ with
$\nu_*(n)=\sum_{p\in\cP_*}\ind_{p\mid n}$. Suppose
$y\ge(\log Q)^C$. Then for $F$ as in \eqref{eq:site}
and a bounded periodic $\pi$ of bounded period,
\begin{equation}\label{eq:masked}
                         G=(1-W)\pi F
\end{equation}
satisfies \eqref{eq:decomp} with
$\widehat G(k)=X^{-1}\sum_{n\in J_X}G(n)e(-ku_n/10)$
in place of $\widehat B_\tau$, on any interval $\mathcal I$
of at most $C_1Q$ consecutive frequencies, $C_1$ fixed.
\end{prop}

The partition below and the use of a power of the preceding
prime polynomial follow Matom\"aki and Radziwi\l\l\
\cite[Lemma 13 and Section 8.2]{MR}. We use an imposed
last range of primes and need concentration, allowing large
individual coefficients. We give the details for a
discrete band, including the cutoff errors over a potentially
unbounded number of stages.

\subsection{Preparing the ranges}

Write $R=\log\log Q$. Start with
$b_1=\min(\tfrac12\log H,R^{1/8})$ and take
$b_{j+1}=b_j^4$ up to the first $J$ with $b_J\ge R^{1/8}$.
Then $b_J\le R^{1/2}$. At stage $1\le j\le J$ take
all full dyadic prime intervals in
$[\exp(\sqrt{b_j}),\exp(b_j)]$, denoting their union
by $\cP_j$. For $j=J+1$, also denoted by $*$, use
the prescribed range $\cP_*$, and write $b_*=CR$.
All families are disjoint. Let $\nu_j$ count the distinct
prime divisors from family $j$.

Restrict $G$ to integers having at least one prime divisor
from each preparatory range. For $j\le J$ the reciprocal
mass is $\tfrac12\log b_j+O(1)$ by Mertens and the
variance of the count on $J_X$ is at most that mass plus
$o(1)$ by counting multiples. The error from pairs is
$O(\exp(2b_J)/X)$, uniformly. By Chebyshev the discarded
density is
\[
                           O\left(\sum_{j\le J}1/\log b_j\right)=o(1)
\]
since $\log b_j=4^{j-1}\log b_1$. In particular there
is no lower bound on the rate of growth of $H$ here.
The loss in band norm $\ell^2$ is $o(1)$ by
\eqref{eq:largesieve}. Also multiply by a smooth function
$\phi(u_n)$ as in the proof of Lemma~\ref{lem:band},
at arbitrarily small fixed cost, say $\epsilon/3$.
Fix $\phi$ for the rest of the proof.

\subsect{One array with a choice of factorizations}
The restricted array, before smoothing, can be represented
at \emph{any} stage $j$ using
\[
       r_j(v)=\frac{F(v)}{1+\nu_j(v)}
                      \prod_{i\ne j}\ind_{\nu_i(v)>0},
\]
where the list includes the last stage. Sum
$\pi(n) f(p)r_j(n/p)$ over divisors $p\in\cP_j$.
For a prime dividing just once this gives the restricted
value divided by $\nu_j(n)$, because $p\le y$.
Even with square divisors, the sum of absolute values
is at most one after normalizing $|\pi|\le1$.
The error in equality is supported on the corresponding
square multiples. By \eqref{eq:largesieve} the band norm
of the smoothed error is $O(\exp(-\sqrt{b_j}/2))$ at
a preparatory stage and $O(\exp(-\kappa R/2))$ at
the last. These costs sum to $o(1)$.

As in Section~\ref{sec:band}, split $\pi(pv)$ into
boundedly many class pairs and take the full rectangles
before inserting $\phi$. For a dyadic interval $[P,2P)$
of stage $j$ the two transforms are now
\begin{equation}\label{eq:shortprod}
\begin{split}
  D_P(k)&=\frac1P\sum_{p\in\cP_P} f(p)e(-k\log(p/P)/10),\\
  B_{j,P}(k)&=\frac P X\sum_{X/(2P)\le v\le 2X/P}
                             r_j(v)e(-k\log(vP/X)/10),
\end{split}
\end{equation}
with the respective class indicators understood.
In particular $D_P$ here has no factor $1/V_P$.
For the convolution with the Fourier coefficients of
$\phi$ retain translations $|\ell|\le b_j$ at each stage.
This is valid even though the cost for an individual
cofactor could be large. The \emph{sum} of the rectangles
at a stage before convolution is the transform of an array
on $[X/2,4X]$ bounded by one. Indeed the conditions on $v$
only remove terms from the absolute bound above, also
for a fixed class pair. Its logarithms lie in
$[-\log2,\log4]$, so \eqref{eq:largesieve} gives band
norm $O(1)$ on every translate. The Fourier tails
$O_\phi(b_j^{-3})$ therefore cost $o(1)$ in total.

\subsection{The estimate at small prime sums}

Choose $\delta>0$ sufficiently small in terms of $\kappa$
as specified below and put $\alpha_j=\delta(1-2^{-j})$,
$1\le j\le J+1$. Assign $k\in\mathcal I$ to the first
stage where
\begin{equation}\label{eq:smallprime}
                  |D_P(k-\ell)|\le P^{-\alpha_j}
\end{equation}
for all dyadic intervals of that stage, allowed translations
and class choices. At the last stage take all remaining
frequencies and separate the terms satisfying
\eqref{eq:smallprime} from the others individually.
Use the representation of the assigned stage at $k$.
The preceding error estimates can be summed even for
these varying choices by the triangle inequality.

At the first stage $P\le\sqrt H$, so that
$\|B_{1,P}(\cdot-\ell)\|_{\ell^2(\mathcal I)}\ll1$
by \eqref{eq:largesieve}. The saving
$\exp(-\alpha_1\sqrt{b_1})$ absorbs the sum over the
$O(b_1)$ dyadic intervals and translations.

For $j\ge2$ each frequency reaching that stage has a
previous witness $P',\ell'$ and class at stage $j-1$
with $|D_{P'}(k-\ell')|>(P')^{-\alpha_{j-1}}$.
Put $u=\log P$, $v=\log P'$, $b=b_{j-1}$,
$h=\lceil u/v\rceil$. At fixed witness, on the subset
satisfying \eqref{eq:smallprime}, the product in
\eqref{eq:shortprod} at $k-\ell$ has $\ell^2$ norm at most
\begin{equation}\label{eq:powered}
 e^{-\alpha_j u+\alpha_{j-1} h v}
        \left\| D_{P'}(\cdot-\ell')^h
                        B_{j,P}(\cdot-\ell)\right\|_{\ell^2(\mathcal I)} .
\end{equation}
We give the length estimate in this expression. Put
$N=X(P')^h/P\ge X$. The product has indices
$n\in[N/2,2^{h+1}N]$ and coefficients bounded by
\[
       \frac{h!}{N}g(n),\qquad
       g(n)=\#\{d\mid n:\ p\mid d\ \Longrightarrow\ p\in\cP_{P'}\}.
\]
The translations give only unit factors. The ordered
$h$ primes account for a divisor with at most $h!$
orderings. For every $Z_1$ counting multiples gives
\[
  \sum_{n\le Z_1}g(n)^2
    \le Z_1\prod_{p\in\cP_{P'}}\sum_{a,b'\ge0}p^{-\max(a,b')}
    \ll Z_1 .
\]
Apply \eqref{eq:largesieve} on each dyadic piece separately,
at its own scale $Z_1\gg X$. The cost in norm on this
piece is $O(h! Z_1/N)$, the change of logarithmic origin
giving a common phase. This avoids any separation requirement
between pieces. Summing bounds the norm in \eqref{eq:powered}
by $\exp(O(h\log(2h)))$.

Here $\sqrt b\le v\le b$, $b^2\le u\ll_C b^8$, also at
the last stage since $R^{1/8}\le b_J\le R^{1/2}$.
The log of \eqref{eq:powered} is therefore at most
\[
        -\delta 2^{-j}u+\delta b+O_C((u/\sqrt b)\log b)
                                       \le -u b^{-1/4}
\]
eventually, uniformly in $j$, since
$2^j\ll\sqrt{\log b}$ by the recurrence for $b_j$.
All choices of the two intervals, translations and classes
cost a polynomial in $b$. Thus the norms summed over
these choices and all the stages are $o(1)$.

\subsection{The remaining frequencies}

At the last stage consider a fixed rectangle and translation
on the set where \eqref{eq:smallprime} fails. We use two
Gram matrices. In the first use prime mass
$(\log p)W_0(p/P)/P$ for a smooth weight $W_0$ as in
\eqref{eq:smoothprime}. Keeping $\log p$ instead of
$\log P$ is important at this precision. The Mellin
calculation there, with only the removal of proper prime
powers, gives uniformly for $|t|\ll Q$,
\[
 \sum_p\frac{\log p}P W_0(p/P)(p/P)^{it}
     =\int W_0(v)v^{it}\dd v+O(P^{-\sigma})
\]
for some $\sigma>0$ depending on $\kappa$. Indeed choose
$\theta$ there with $1/2-\theta-1/\kappa>0$.
Take $2\delta<\sigma$. The values $(\log P)D_P(k-\ell)$
are coefficients of a bounded-norm vector for this measure,
absorbing $\log P/\log p$ into that vector. As in
\eqref{eq:largecoeff}, on a set of $M_0$ retained indices
the Gram row sums are $O(1)+O(P^{-\sigma})M_0$.
Since the threshold squared is at least $P^{-2\delta}$
for the normalized coefficients, absorption gives
\begin{equation}\label{eq:few}
        M_0\ll P^{2\delta},\qquad
               \sum_{\rm retained}|(\log P)D_P(k-\ell)|^2\ll1 .
\end{equation}

On any such set the second factor in \eqref{eq:shortprod}
has sum of squares $O(1)$, even for $Q>X/P$. Give integers
of size $Y=X/P$ mass $W_1(n/Y)/Y$ for a fixed smooth
nonnegative function supported in $(1/4,3)$ and equal
to one on $[1/2,2]$. The Gram entries for the corresponding
logarithmic phases have size
\[
             O((1+|k-k'|)^{-2})+O(X^{-c_1})
\]
for a fixed $c_1>0$. For $|k-k'|\le X^{1/4}$ compare
with the integral at cost $O((1+|k-k'|)/Y)$ and integrate
by parts twice. For larger gaps use the second derivative
estimate at size $\asymp |k-k'|/Y^2$ and partial summation,
giving $O(\sqrt{|k-k'|}/Y+|k-k'|^{-1/2})$.
Here $|k-k'|\ll X$ and $Y=X^{1-o(1)}$.
By \eqref{eq:few} the number of retained indices is only
polylogarithmic in $X$, so the absolute row sums are
bounded. Duality gives the claimed bound on $B_{*,P}$.

Consequently Cauchy--Schwarz bounds the $\ell^1$ norm
of the large part of the product by $O(1/\log P)$.
The sum over the last dyadic intervals is $O_{\kappa,C}(1)$.
For the translations use the fixed absolute Fourier sum
of $\phi$. Together with the small terms and cutoff errors
this proves Proposition~\ref{prop:shortband}.

\begin{cor}\label{cor:shortspan}
Consider uniformly bounded arrays approximable in
$\limsup_X\|\cdot\|_2$ by fixed finite linear combinations
of \eqref{eq:masked} with the same mask, possibly different
periods and data. Under the hypotheses of
Proposition~\ref{prop:shortband}, if all their inner
products with $n^{it}$, $|t|\ll Q$, tend to zero,
their $\cN_{1,H}$ tends to zero.
\end{cor}

\begin{proof}
The decomposition \eqref{eq:decomp} persists under this
approximation by \eqref{eq:largesieve}, choosing the
precision of each individual term after the combination
is fixed. At order one we have \eqref{eq:blocktwist}
directly from \eqref{eq:short} if the local norms are
large, with no class and $\tau=0$. The Jackson kernel
argument leading to \eqref{eq:energy} and the subsequent
duality apply unchanged.
\end{proof}

\section{Projecting onto the global modes}\label{sec:projection}

The primes available in \eqref{eq:site} may have insufficient
reciprocal mass for \eqref{eq:mark} to give arbitrarily
small error. We need to control the effect of the missed
integers on all large coefficients at once. Here is the
projection that will do this. The height bound is preserved
under every fixed finite product of modes, even though the
constant in the bound may change.

\begin{prop}\label{prop:projection}
Let $|G|\le1$ and let the test modes be either those
of \eqref{eq:mode} or, at order one, just the powers
$n^{it}$ with $|t|\ll Q$. Suppose that for some
$0\le\rho\le1$ and every fixed finite sum $A$ of the
chosen modes with fixed complex coefficients,
\begin{equation}\label{eq:rho}
                 |\ip{G}{A}|\le \rho\|A\|_1+o_A(1).
\end{equation}
After passage to a subsequence there exist $P_X$ with
$|P_X|\le\rho$ such that
\begin{enumerate}
\item $P_X$ can be approximated arbitrarily closely in
$\limsup_X\|\cdot\|_2$ by such finite sums,
\item $\ip{G-P_X}{M}\to0$ for every chosen mode $M$.
\end{enumerate}
These conclusions require no length or prime hypotheses.
Under the hypotheses on $G,Q,H$ and zeros of
Proposition~\ref{prop:linear}, except for the vanishing
of the coefficients, also $\cN_{s,H}(G-P_X)\to0$.
\end{prop}

\begin{proof}
The two properties imply the additional conclusion in the stated range. Indeed every
mode satisfies $\cL_\kappa$ and the property is linear
and closed under the indicated approximation among
uniformly bounded arrays. Apply Proposition~\ref{prop:linear}
to $G-P_X$. The construction of the first two properties
uses no hypothesis on zeros or prime sums.

Choose modes $M_1,\ldots,M_j$ on nested subsequences,
passing at each step to a limiting joint law of
$(G,M_1,\ldots,M_j)$ on the compact product of the disk
and $j$ circles. Here use the probability measure on $J_X$,
which changes bounded averages by $o(1)$. Start with a
limiting law of $G$ alone. Each joint law projects to
the preceding one. In that law let $P_j$ be the conditional
expectation of $G$ on the circle coordinates, with $P_0$
constant. Then $|P_j|\le\rho$ almost surely. Indeed Laurent
monomials in those coordinates are modes, so \eqref{eq:rho}
passes to every trigonometric polynomial. Density in $L^1$
of the law of the coordinates gives the assertion by duality.

On the current subsequence consider all extensions of the
law by one further mode $M$ on a further subsequence, with
arbitrary fixed constants in \eqref{eq:mode}. Let
\[
        \delta_j=\sup\left|\E\big((G-P_j)\ov M\big)\right|
\]
over these extensions. Choose an extension giving at least
$\delta_j/2$ and take its mode as $M_{j+1}$, using the
constant one if $\delta_j=0$. By orthogonality and
Cauchy--Schwarz,
\[
               \E|P_{j+1}|^2-\E|P_j|^2
            =\E|P_{j+1}-P_j|^2\ge\delta_j^2/4 .
\]
Thus $\delta_j\to0$, and the $P_j$ are Cauchy in mean
square in their common successive laws.

For each $j\ge1$ choose a trigonometric polynomial $A_j$
of those $j$ coordinates of modulus at most $\rho$
everywhere and within $1/j$ of $P_j$ in $L^2$.
One can first use continuous approximation, project onto
the disk of radius $\rho$ and take product Fej\'er means.
On a diagonal subsequence every finite joint law converges
as required. Earlier undefined initial values of modes
can be filled in with ones. Choose $j(X)\to\infty$
slowly enough that empirical distances between all
$A_i,A_l$ with $i,l\le j(X)$ differ from their limiting
distances by at most $1/j(X)$. Put
\[
               P_X=A_{j(X)}(M_1,\ldots,M_{j(X)}).
\]
The Cauchy property gives the first conclusion. If $M$
is any mode on this diagonal, then for every fixed $j$
\[
 \limsup_X|\ip{G-P_X}{M}|
 \le\delta_j+1/j+
          \limsup_X\|P_X-A_j(M_1,\ldots,M_j)\|_2 .
\]
Indeed on a subsequence realizing the upper limit we
can extract the joint law with $M$ as an extension
considered at step $j$, replacing $P_j$ by the continuous
function $A_j$ at cost $1/j$. Let $j\to\infty$ to obtain
the second property.
\end{proof}

\section{Measuring the missing integers}\label{sec:sieve}

We prove Theorem~\ref{thm:size}. Fix an admissible
$\kappa$ and suppose $c_s>\kappa$, the other case giving
only the trivial bound for the constant we obtain.
Choose $\kappa<C<c_s$. Use the primes $\cP$, count $\nu$
and mass $V$ of \eqref{eq:mark}. All are below the
available threshold eventually. Put
\[
                      W(n)=\ind_{\nu(n)=0},\qquad
                                  \rho=\kappa/C .
\]
We need the density $\rho$ in two different senses.

\begin{lem}\label{lem:mask}
For any $H\to\infty$ one has
\begin{equation}\label{eq:masknorm}
     \cN_{s,H}(W-\rho)=o(1),\quad
     \cN_{s,H}(W)=\rho+o(1),\quad
     \cN_{s,H}(1-W)=1-\rho+o(1).
\end{equation}
Moreover for any fixed finite
sum $A$ of modes of order $s$ with fixed coefficients,
\begin{equation}\label{eq:mask}
                    \frac1X\sum_{n\in J_X} W(n)|A(n)|
                                      =\rho\|A\|_1+o(1).
\end{equation}
These estimates are unconditional subject to the size
assumptions.
\end{lem}

\begin{proof}
Consider $b$ distinct fixed integer translates of $W$.
At every $p\in\cP$ their roots are disjoint eventually.
To compute the average of their product over $J_X$,
remove the event at each such $p$ that one of these
roots is hit. The local probability is $b/p$.
For any $j$ fixed distinct primes the probability of the
intersection differs from the product by $O(b^j/X)$
by counting classes. This error summed over the primes
is $o(1)$ for fixed $j$. Bonferroni at fixed rank and
then increasing the rank gives
\[
             \prod_{p\in\cP}(1-b/p)+o(1)=\rho^b+o(1)
\]
for the proportion surviving. The limiting upper bound for
the $j$-th elementary sum is $(b\log(C/\kappa))^j/j!$.
Center and use the fixed-block proof of \eqref{eq:centered}
with no rotation. This gives the first assertion of
\eqref{eq:masknorm}, and the others follow by the triangle
inequality. Counting the shifts over the whole interval
here avoids a length condition on each window.

For the second assertion first test $W-\rho$ against a
single mode. Truncate inclusion-exclusion at fixed rank
with arbitrarily small limiting mean absolute error,
by the same argument with one vertex. For each imposed
divisor $d\le(\log Q)^{Cj}$ in a fixed rank $j$, separate
the classes modulo the period $m$, coprime to $d$
eventually. If $|t|\le X^{1/4}$, on each class modulo
$dm$ the sum of $n^{it}$ equals the integral divided
by $dm$ with error $O(1+X^{1/4})$. For $|t|>X^{1/4}$
use \cite[Lemma 7.1]{R} with a single logarithm and
$|t|\ll X^s$ to obtain a power saving both with and
without the divisibility restriction. There are only
$(\log X)^{O_{j,C}(1)}$ divisors under consideration.
Thus insertion of $W$ multiplies the unrestricted
mode average by $\prod_{p\in\cP}(1-1/p)=\rho+o(1)$
up to $o(1)$. Finally $|A|$ is a continuous function
of finitely many circle coordinates. Approximate it
uniformly by a trigonometric polynomial and use closure
under products and conjugation.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:size}]
At order one write $F'=\psi F$ and take only the modes
$n^{it}$ with $|t|\ll Q$. At higher orders write $F'=F$
and use all modes \eqref{eq:mode}. Put $G=(1-W)F'$.
For every finite sum $A$ of the chosen modes as in
Lemma~\ref{lem:mask}, the detector bounds give
\[
             |\ip{G}{A}|\le|\ip{WF'}{A}|+o(1)
                                \le\rho\|A\|_1+o(1).
\]
On a subsequence realizing the upper limit, apply
Proposition~\ref{prop:projection} and extract again. It
gives $|P_X|\le\rho$ and limiting orthogonality of $G-P_X$
to the chosen modes. We use the modified projection
\[
                          P'_X=\frac{1-W}{1-\rho}P_X .
\]
Then $P'_X-P_X$ is also orthogonal in the limit to every
chosen mode, since $\ip{W-\rho}{M}=o(1)$ for each mode
by the proof of Lemma~\ref{lem:mask}. Indeed approximate
$P_X$ by fixed finite sums and use closure of the modes
under products and conjugation.

The reason to put the factor $1-W$ back is that we can
now use just the fixed range $\cP$ to show
\begin{equation}\label{eq:projected}
                          \cN_{s,H}(G-P'_X)=o(1).
\end{equation}
At order one apply Corollary~\ref{cor:shortspan}.
Both $G$ and $(1-W)n^{it}$ have form \eqref{eq:masked},
taking the same power for the two functions in
\eqref{eq:site} in the latter case. Thus $G-P'_X$ has
the required approximation and orthogonality.
At $s\ge2$ use the fixed-range variant
\eqref{eq:fixedlength}, whose length condition follows
from $C<c_s$. Here $G$ has property \eqref{eq:linear}
using just this exponent $C$. In fact with
$r(v)=F(v)/(1+\nu(v))$ one has
\begin{equation}\label{eq:split}
             (1-W(n))F(n)=
             \sum_{\substack{p\in\cP\\p\mid n}}f(p) r(n/p)+o_{L^2}(1).
\end{equation}
Each term at a prime dividing just once gives $F(n)/\nu(n)$.
For $p^2\mid n$ it is bounded by $1/(1+\nu(n))$, so the
sum is bounded by one and the square exceptions cost
$o(1)$. The total coefficient cost is $\sum V_P=O_{\kappa,C}(1)$.
The same applies to every $(1-W)M$ with its periodic factor.
Thus $G-P'_X$ also has these approximations at fixed $C$,
proving \eqref{eq:projected}.

By taking absolute values on each cube and using
\eqref{eq:masknorm},
\[
 \cN_{s,H}(F')\le
  \cN_{s,H}(W)+\frac{\rho}{1-\rho}\cN_{s,H}(1-W)+o(1)
                                              =2\rho+o(1).
\]
Let $C\uparrow c_s$ or $C\to\infty$ when $c_s=\infty$.
Any fixed admissible absolute $\kappa$ gives $C_*=2\kappa$,
and at order one we may let $\kappa\downarrow2$.
\end{proof}

The missed integers carry at most $\rho$ in the local norm.
They can also cancel global coefficients of the part
detected by the primes, which accounts for the second
$\rho$. If the detector hypothesis is imposed separately
on $WF'$ for each such range, the second term can be omitted
by applying the relevant detection statement directly to $G$.

\subsect{What would give the constant two at order one}
At order one there is only one estimate on primes beyond
classical asymptotics in this argument. To specify the
remaining gap, suppose additionally that
\eqref{eq:smoothprime} holds for every fixed smooth $W$
as there, uniformly for $|u|\ll Q$ and
$(\log Q)^{1+\eta}\le P\le(\log Q)^C$ for each fixed
$C>1+\eta>1$. We do not deduce this assumption from RH.
In the range $\fast HQ$, the proof of Lemma~\ref{lem:band}
then works for every $\kappa>1$. No graph is needed at
order one, so use \eqref{eq:split} and that lemma directly
on $G-P'_X$ in the proof above. This gives $C_*=2$
at order one under the additional hypothesis, for
$\fast HQ$. By \eqref{eq:groups} no smaller constant would
work uniformly over fixed apertures even with this
restriction on length. To cover all $H\to\infty$ by
the argument of Section~\ref{sec:layers}, a power saving
in $P$ for the estimate with weight $\log p$ in place
of $\log P$ would suffice.

In contrast, the prime estimate itself fails for
$P=(\log Q)^b$ with fixed $0<b<1$. Take $W$ as in
\eqref{eq:smoothprime}. All primes in the support are
below $Z$ of Lemma~\ref{lem:resonator} eventually.
The expectation of $|1-p^{iU}|$ in that proof is
$O(d^{-1/2})+o(1)$ uniformly for each such prime.
Hence a choice of $U$ makes their normalized weighted
sum of errors $o(1)$ by Chebyshev's prime bound.
The left side of \eqref{eq:smoothprime} at $u=U$ has
modulus tending to $\int W$, by the ordinary prime
number theorem. The right side tends to zero by partial
integration. This gives a limitation of that particular
prime estimate.

\section{Two one-variable mean estimates}\label{sec:identification}

A large global sum of $F(n)n^{-it}$ is a statement about
the entire cofactor weight. We show first what it forces
on the smaller primes. Then we evaluate such sums at a
specified close twist. Both arguments are unconditional,
and in this section there is no height bound on $t$.

\subsection{Prefixes with a given cofactor}

In a prefix $n\le Z$ with $Z\asymp X$ write $n=ad$ with
$a=S_y(n)$ and $d=R_y(n)$. For a $y$-rough $d$ (meaning
$R_y(d)=d$) put $W=Z/d$ and let $\Psi(W,y)$ count the
$y$-smooth integers $\le W$. We recall the bounds of
\cite[(4.6)]{R}. For $0<\alpha<1/2$, $\beta\ge2$,
summing over these $d\le Z$,
\begin{align}
 \sum_{W<y^\alpha}\frac1d&\ll\alpha+1/\log y,&
 \sum_{W\le y^\beta}\frac1d&\ll 1+\beta,&
 \frac1Z\sum_{W>y^\beta}\Psi(W,y)&\ll1/\beta .            \label{eq:ends}
\end{align}
The first two follow by the upper sieve estimate
$O(v/\log y)$ for the number of $y$-rough integers up to
$v\ge y$, and dyadic summation, treating $d=1$ separately.
For the last one, on writing $d=R_y(n)$, the mean of
$\log(Z/d)=\log(Z/n)+\log S_y(n)$ on the prefix is
$O(\log y)$ by counting prime powers. If $Z<y$, only $d=1$
occurs and $\log Z/\log y=1+o(1)$. These estimates hold
uniformly for $Z/X$ in any compact subinterval of
$(0,\infty)$.

\begin{lem}[From a class to a character]\label{lem:halasz}
Let $F$ be as in \eqref{eq:site}, $C_3\ge1$ fixed and
$\pi$ a $\D$-valued function of bounded period.
If for some interval $I\subset[1,C_3 X]$
\[
                   \left|\sum_{n\in I}\pi(n)F(n)n^{-it}\right|\gg X,
\]
there are a primitive $\chi$ of bounded conductor and
$u=O(1)$ with $\cD(f,\chi n^{i(t+u)};y)\ll1$.
\end{lem}

\begin{proof}
Use one of the two prefix endpoints to get a large sum
up to $Z\asymp X$. In the splitting just described, discard
the ends by \eqref{eq:ends} at sufficiently small fixed
$\alpha$ and large fixed $\beta$. Since the remaining
reciprocal mass of the $d$ is bounded, there is a $d$ with
$y^\alpha\le W\le y^\beta$ such that
\[
   \left|\frac1W\sum_{a\le W}
             \pi(ad) f(a)a^{-it}\ind_{S_y(a)=a}\right|\gg1 .
\]
At the primes of the period $m$ of $\pi$, split according
to the exact valuations of $a$, discarding large ones with
arbitrarily small loss. On a remaining piece write $a=rn$
with $r$ bounded and supported on primes dividing $m$,
$(n,m)=1$. Expand the periodic function of $n$ on these
units in Dirichlet characters. By multiplicativity some
character $\xi$ modulo $m$ gives a large mean up to $W/r$
for
\[
                         f(n)n^{-it}\ov{\xi(n)}
                                         \ind_{S_y(n)=n}.
\]
Hal\'asz's theorem in the second bound of
\cite[Corollary 1]{GS}, with a sufficiently large fixed
height cutoff, gives bounded distance from $n^{iu}$
up to $W/r$ with $u$ bounded. Up to $y$ the smoothness
indicator at primes is one. The cost of extending the
distance to $y$ when necessary is $O_\alpha(1)$ in its
square by Mertens. Passing to the inducing primitive
character changes only boundedly many primes. This gives
the claim.
\end{proof}

\subsection{Removing the specified frequency}

\begin{prop}\label{prop:mean}
Let $\chi$ be primitive of bounded conductor,
$\cD(f,\chi n^{it};y)\ll1$, and take $z\to\infty$ with
$\log z=o(\log y)$. Uniformly for $\pi$ as in
Lemma~\ref{lem:halasz} and $0\le c\le C_3$ one has
\begin{equation}\label{eq:mean}
          \frac1X\sum_{n\le cX}\pi(n)F(n)n^{-it}
             =c m_z\int_{\bZ}\pi(v)P_z(v)\dd v+o(1).
\end{equation}
In particular, for every fixed $C_4$,
\begin{equation}\label{eq:meanerror}
 \sup_{\substack{I\subset[1,C_3X]\\ |u|\le C_4}}
 \left|\frac1X\sum_{n\in I}\pi(n)n^{iu}
             \big(F(n)n^{-it}-m_zP_z(n)\big)\right|=o(1).
\end{equation}
\end{prop}

\begin{proof}
Define the multiplicative function and its mean
\[
      G(a)=f(a)a^{-it}\ov{\Theta(a)}\ind_{S_y(a)=a},
              \qquad M(W)=\frac1W\sum_{a\le W}G(R_z(a)).
\]
The real cost $\sum_{p\le y}(1-\Re G(p))/p$ is bounded,
and so is its extension to $y^\beta$ for fixed $\beta$.
We first show, uniformly for $y^\alpha\le W\le y^\beta$
and $\D$-valued $J$ of bounded period,
\begin{equation}\label{eq:splitmean}
 \frac1W\sum_{a\le W}J(a)G(a)
           = M(W)\int_{\bZ} J(v)G(S_z(v))\dd v+o(1).
\end{equation}

\subsect{The periodic test on the smooth part}
As before fix the period $m$ after extraction, write
$a=rn$, $(n,m)=1$ with $r$ supported on its primes,
truncate $r$ at a large fixed bound and expand $J(rn)$
in characters. A nonprincipal character gives $o(1)$ in
the normalized sum at each fixed $r$. Otherwise Hal\'asz
as above would put $G$ at bounded distance from a twist
of that character of bounded height up to $W/r$. Such
twists have unbounded distance from one there by the
prime number theorem in fixed progressions and partial
summation, uniformly at bounded heights. This contradicts
the bounded real cost by the triangle inequality for
$\cD$. For disk values this inequality follows by realizing
each prime value as the mean of an independent unit
phase and using the $L^2$ triangle inequality for their
differences, then summing with weights $1/(2p)$.

For the principal part use \cite[Lemma 4.3]{R} for
$G(n)\ind_{(n,m)=1}$ at $W/r$ with small-prime cutoff
$z$. Its hypotheses hold since $\log z=o(\log(W/r))$
and the real cost is bounded, including the fixed primes
of $m$. It gives the Euler mean up to $z$ times $M(W/r)$,
up to $o(1)$, with no division by the Euler mean. By
\cite[Lemma 4.1]{R} for $G\circ R_z$ at reference size
$y$,
\begin{equation}\label{eq:continuity}
                  M(W/r)=M(W)+o(1)
\end{equation}
for fixed $r$. Indeed the two arguments have logarithms
to base $y$ in a common compact subinterval of $(0,\infty)$
and differ in that variable by $o(1)$.
The Euler mean has factors $1-1/p$ at $p\mid m$.
Multiplying by $G(r)/r$ and the average of $J(rn)$ over
the units gives exactly the part of the integral in
\eqref{eq:splitmean} with those valuations. The omitted
tails are arbitrarily small in both measures since
$\sum_{r:\,p\mid r\Rightarrow p\mid m}1/r$ converges.
This proves \eqref{eq:splitmean}.

\subsect{Restoring the cofactor}
Take first $c$ bounded away from zero, $Z=cX$, and keep
the middle range of \eqref{eq:ends}. In the term for $d$
use $J(a)=\pi(ad)\Theta(a)$. After bounding the valuations
at primes of the conductor by a large fixed integer this
is periodic with bounded period. Set the exceptional values
to zero. The losses in both means in \eqref{eq:splitmean}
are arbitrarily small by counting multiples, uniformly in
$d$. Thus the formula extends to this $J$.

At every prime up to $z$, including those of the period
and conductor, $d$ is a unit. Change variables by multiplication
by $d$ in just these coordinates of Haar measure. By
\eqref{eq:theta},
\[
 \int_{\bZ}\pi(dv)\Theta(v)G(S_z(v))\dd v
           =\ov{\chi(d)}\int_{\bZ}\pi(v)P_z(v)\dd v,
\]
where $\pi(dv)$ denotes evaluation at the product.
The reciprocal mass bound in \eqref{eq:ends} controls
the sum of the errors. We may restore both tails in the
main term since $|M(W)|\le\Psi(W,y)/W$. This last bound
holds because $G(R_z(a))$ vanishes unless $a$ is $y$-smooth.
The scalar multiplying $c$ times the integral is
\begin{equation}\label{eq:cofactor}
 \sum_{\substack{d\le cX\\R_y(d)=d}}
      \frac{B(d)d^{-it}\ov{\chi(d)}}d M(cX/d).
\end{equation}
For $c=1$ it is exactly $m_z$ by \eqref{eq:mz}. Its
difference from that value is $o(1)$ uniformly on compact
positive $c$-ranges. Indeed take a common middle range
$\alpha\le\log(X/d)/\log y\le\beta$. The two discarded
tails for $cX/d$ use endpoints displaced by $O(1/\log y)$.
On the middle range apply the equicontinuity used in
\eqref{eq:continuity}, since the displacement is $o(1)$
and the reciprocal mass is bounded for fixed $\alpha,\beta$.
Let $\alpha\downarrow0$ and $\beta\to\infty$ last.
For $c$ small both sides of \eqref{eq:mean} are $O(c)$.
This proves \eqref{eq:mean}.

Finally apply the same formula to $H_z$ with the same
threshold $y$ and pair $(\chi,t)$, choosing the exact twist
at all prime powers above $z$ and on the rough part.
Its $P_z$ is unchanged and its scalar is $\lfloor X\rfloor/X$.
Subtract, take differences of prefixes and use partial
summation for $n^{iu}$ away from zero, discarding a short
initial interval at arbitrarily small cost. This gives
\eqref{eq:meanerror}.
\end{proof}

\section{Identifying the model and treating very short windows}\label{sec:replacement}

We now finish Theorem~\ref{thm:detect} and prepare the
remaining slow site in Theorem~\ref{thm:prescribed}.
We first work under GRH, returning also to the weaker
hypotheses at order one. Two facts make it
possible to prescribe a model. Two twists sufficiently
close to the same function must agree to high accuracy
when measured up to enough primes. And the error after
subtracting the model still has the form \eqref{eq:site}.

\subsection{Separation at the relevant height}

Suppose $R\to\infty$, $\fast zR$, and two primitive
characters $\chi,\chi'$ of bounded conductor and heights
$t,t'$ bounded in modulus by $R^{D'}$ for fixed $D'$
give bounded distance up to $z$ to the same multiplicative
function. Then
\begin{equation}\label{eq:unique}
            \chi=\chi'\quad\text{eventually},\qquad
                        |t-t'|\log z\ll1 .
\end{equation}
Indeed by the triangle inequality the distance between
the twists is bounded. Restrict it to $p>(\log R)^{30}$.
Use the GRH prime estimate \cite[(7.1)]{R}, from
\cite[Section A.20]{Vhex}, on dyadic intervals with
parameter $R$ up to $R^2$, and with the lower dyadic
endpoint as parameter above that. On any subinterval
of $[P,2P]$ this replaces
$\sum\chi(p)\ov{\chi'(p)}p^{i(t-t')}$ by the corresponding
integral with density $1/\log v$ in the principal case,
and by zero otherwise, up to
$O_{D'}(P^{1/2}(\log(2RP))^4)$. After partial summation
with weight $1/p$ the errors sum to $o(1)$.
The reciprocal mass diverges, forcing a principal product
and hence equality of primitive characters. With
$u=|t-t'|$ the remaining integral in the log variable
is bounded below by
\[
  \int_{30\log\log R}^{\log z}\frac{1-\cos(uv)}v\dd v
    \ \ge\
  \min\left(\log^+(u\log z),\log\frac{\log z}{30\log\log R}\right)-O(1),
\]
where $\log^+v=\max(0,\log v)$ for $v>0$ and $\log^+0=0$. Split at $1/u$ for $u>0$ and integrate
the cosine by parts above it. This proves \eqref{eq:unique}.

\subsection{The half-difference is itself an admissible array}

\begin{prop}\label{prop:one}
Assume GRH and \eqref{eq:length}. Suppose $\fast yQ$,
$\cD(f,\chi n^{it};y)\ll1$, $\chi$ primitive of bounded
conductor, $|t|\le Q^{D'}$ with $D'$ fixed. Take
$\fast zQ$ with $\log z=o(\log y)$. For any fixed
$L_0(n)=a n+b$ with $a\in\N,b\in\Z$, and bounded
periodic $\pi$ of bounded period,
\begin{equation}\label{eq:one}
          \cN_{s,H}\big(\pi(n)(F-m_zH_z)(L_0(n))\big)=o(1).
\end{equation}
\end{prop}

\begin{proof}
Start with $L_0(n)=n$. Put $D_0=(F-m_z H_z)/2$.
For $d=R_z(n)$ one has the exact factorization
\begin{equation}\label{eq:half}
  D_0(n)= f(S_z(n))\,
       \frac{f(S_y(d))B(R_y(d))-m_z\chi(d)d^{it}}{2}.
\end{equation}
The last factor is an admissible cofactor weight at
threshold $z$. If \eqref{eq:one} fails, the already proved
case \eqref{eq:length} of Theorem~\ref{thm:detect} gives
a class of bounded modulus and a height $|\tau|\ll Q^s$
such that the sum of $D_0(n)n^{-i\tau}$ on this class has
modulus $\gg X$, on a subsequence. By Lemma~\ref{lem:halasz}
at threshold $z$, $f$ is close up to $z$ to a twist with
height $\tau+O(1)$ and bounded conductor. It is also close
to the given twist up to $z$. By \eqref{eq:unique} with
$R=Q$ we have $\tau-t=O(1)$. Now \eqref{eq:meanerror}
applied at the original threshold $y$ contradicts that
large class sum. Notice the two different thresholds at
which we used the mean estimates.

For the affine case, transfer a putative local lower bound
to the argument $v=a n+b$. More explicitly, extend the
array by zero for the purpose of \eqref{eq:short} at the
$O_{a,b}(1)$ endpoints of $J_X$ for which $v\notin J_{aX}$.
This changes the local quantity by $o(1)$ by
\eqref{eq:maximal}. The block selection from
\eqref{eq:short} gives $\gg Q$ disjoint blocks of length
$\asymp H$ with large norm, and we can omit those meeting
the excluded ends. The image hull of $[r,r+l-1]$ is
$[ar+b,a(r+l-1)+b]$. Use the periodic weight equal to
$\pi((v-b)/a)$ on $v\equiv b\bmod a$ and zero elsewhere.
The nonzero cubes have all steps divisible by $a$, so
the unnormalized sums are unchanged and the new norms
are still large. Each image hull contributes at all its
points at a minimum length $H'\asymp H$ chosen at most
the shortest hull. The new resolution is comparable to $Q$.
Apply the first argument for detection at size $aX$ to
\eqref{eq:half}, whose scalar remains defined at $X$.
The threshold $z\le X\le aX$ is admissible. The final use
of \eqref{eq:meanerror} is at size $X$, on $J_{aX}$
with $C_3\ge 2a+1$. It uses exactly this original scalar.
\end{proof}

\subsection{Unrestricted sums at order one}

We prove \eqref{eq:oneiff}. Assume first $\fast yQ$ and
the unrestricted detector bounds for $\psi F$. If
$Q\to\infty$, Theorem~\ref{thm:size} with $c=\infty$
gives the desired cancellation under RH for $\zeta$.
When $Q$ is bounded, all allowed intervals have length
$\gg X$. Their indicators on $J_X$ can be approximated
to arbitrary fixed mean accuracy by linear combinations
of powers $n^{it}$ with bounded heights and bounded
coefficient cost. Indeed pass to $\log(n/X)$, smooth
the two ends and use Fej\'er approximation on the circle
of length ten. The bounds are uniform in the endpoints.
Thus the assertion follows in this case even without RH.
Subsequence extraction suffices to combine the cases.

Conversely suppose $\cN_{1,H}(\psi F)=o(1)$. If $Q\to\infty$,
partition $J_X$ into intervals $I$ of lengths in $[H,2H]$.
Every subinterval of $I$ can be written as a difference
of two intervals of lengths in $[H,3H]$ in $J_X$, by
adjoining $H$ points on the same side where space is
available. Both intervals lie within distance $3H$ of
every point of $I$. It is convenient here to recall that
vanishing of \eqref{eq:norm} at one fixed aperture implies
vanishing at each larger fixed aperture. Indeed for
$J$ allowed at $x$ with the larger aperture, all points
of $J$ have their original maximal function at least the
norm on $J$. A centered average about $x$ of radius
$O(|J|)$ therefore dominates that norm up to a fixed
factor. Apply the $\ell^2$ maximal inequality to this
bounded sequence of original maxima. Now $n^{-it}$ with
$|t|\ll Q$ has bounded variation on each $I$.
Partial summation and the interval difference observation
bound its twisted sum of $\psi F$ on $I$ by a constant
times $|I|$ times the enlarged maximum at any point of
$I$. Summing gives the required conclusion.

If $Q$ is bounded a different argument is needed, since
an allowed interval can be the whole dyad. Suppose a large
unrestricted twisted sum exists at bounded height $\tau$.
By Lemma~\ref{lem:halasz} obtain a primitive $\chi$ of
bounded conductor and a bounded $t=\tau+O(1)$ with
$\cD(f,\chi n^{it};y)\ll1$. Use any $z\to\infty$
with $\log z=o(\log y)$. Partial summation of
\eqref{eq:mean} gives, uniformly for bounded $v$,
\[
 \frac1X\sum_{n\in J_X}\psi(n)F(n)n^{-iv}
    =m_z\left(\int_{\bZ}\psi P_z\right)X^{i(t-v)}
             \int_1^2 u^{i(t-v)}\dd u+o(1).
\]
At $v=\tau$ the scalar times the profinite integral
must have modulus bounded below. At $v=0$ we have
$|\int_1^2 u^{it}\dd u|=|2^{1+it}-1|/|1+it|\gg1$
for bounded $t$. Thus the untwisted mean on $J_X$ is
large, a contradiction. This direction used only
$y\to\infty$, with no hypothesis on zeros.

\subsection{No restriction on the length in detection}

\begin{proof}[Completion of Theorem~\ref{thm:detect}]
The reverse bound for $s\ge2$ was proved in
Section~\ref{sec:ingredients}, and necessity of $\fast yQ$
follows from Theorem~\ref{thm:signs}. At order one
the result follows from \eqref{eq:oneiff}, since the
class bounds on $F$ imply the unrestricted bounds on
$\psi F$. Now take $s\ge2$. Suppose $\fast yQ$
and $\cN_{s,H}(\psi F)\gg1$ along a sequence. In the case
\eqref{eq:length} we already have detection. Otherwise
after extraction either $Q$ is bounded or
$Q\to\infty$ and $H\le(\log Q)^{C'}$ for a fixed $C'$.
In the latter case $\log Q\sim\log X$, so $\fast yX$.
In both cases \cite[Theorem 2.2, cases 1 and 2]{R}
at the single form $n$ gives a primitive character of
bounded conductor and a height $|t|\ll Q^s$ such that
$\cD(f,\chi n^{it};y)\ll1$. Indeed the height condition
there has just the moment of order zero. The factor $\psi$
is permitted in the direct assertion there.

We claim that $|m_z|\gg1$ for some $z\to\infty$ with
$\log z=o(\log y)$. If $\fast yX$, take $z=L^{1/4}$
and apply \cite[Corollary 2.3]{R} with this pair, whose
height is polynomial in $X$. The model has norm at most
$(1+o(1))|m_z|$, proving the claim. In the remaining
case $Q$ is bounded. Choose $R\to\infty$ sufficiently
slowly with $\fast yR$ and $R\le X^{1/3}$, and take
$H'=\lfloor X/R\rfloor$, $z=\exp(\sqrt{\log y\,\log\log(10+R)})$.
Then $H'\le H$ eventually and Proposition~\ref{prop:one}
applies at $H'$ to the given bounded height. Since the
local quantity at $H$ is at most that at $H'$, the same
claim follows.

A large scalar suffices here to recover an actual class
sum of $F$. Choose a fixed large integer $W$ containing
all primes of the bounded conductor and prescribe
$v\equiv1$ modulo a common multiple $m_0$ of that conductor
and all primes up to $W$. We may take a single bounded
$m_0$ supported on those primes for all the characters.
On this class $\Theta(v)=1$ and $S_W(v)=1$. Hence
\begin{equation}\label{eq:goodclass}
  \int_{\bZ}\ind_{v\equiv1\bmod m_0}P_z(v)\dd v
   =\frac1{m_0}\prod_{W<p\le z}\left[
      \left(1-\frac1p\right)
         \sum_{r\ge0}\frac{f(p^r)\ov{\chi(p^r)}p^{-itr}}{p^r}\right].
\end{equation}
The log modulus of each factor is
$-(1-\Re(f(p)\ov{\chi(p)}p^{-it}))/p+O(p^{-2})$ for
$W$ sufficiently large. Thus the product is bounded away
from zero. Apply \eqref{eq:mean} on $J_X$ by subtracting
prefixes. This gives the desired detection at height $t$.
\end{proof}

\section{Why only the sum of heights needs a bound}\label{sec:several}

We prove the sufficiency of \eqref{eq:two} under GRH.
The phase from the other forms need not vary slowly in
the presence of very large, mutually canceling heights.
We will use a lower bound for one of two products to
force exactly the derivative control needed after turning
all those powers into a single twist at the remaining site.

\subsection{Changing the small-prime cutoff}

There is a minor issue of uniformity. The scalar in
\eqref{eq:mz} and the profinite function both depend on
$z$. We need to move the cutoff in a product without
dividing by an Euler factor.

\begin{lem}\label{lem:trim}
At a given site with the data of \eqref{eq:distance} and
$|t|\le X^D$ take $a\le b\le L^{1/4}$, $a\to\infty$,
$\log b=o(\log y)$. Put
\[
 C_{a,b}=\prod_{a<p\le b}\left[
      \left(1-\frac1p\right)\sum_{r\ge0}
            \frac{f(p^r)\ov{\chi(p^r)}p^{-itr}}{p^r}\right].
\]
Then $m_a=C_{a,b}m_b+o(1)$. Changing $m_a H_a$ to
$m_b H_b$ at this site in \eqref{eq:product} costs
$o(1)$ in $\cN_{s,H}$, with any other factors as in
\eqref{eq:site} at divergent thresholds or their models.
\end{lem}

\begin{proof}
The summand defining $m_a$ is an array of
type \eqref{eq:site} with the original threshold $y$.
Its multiplicative function is one on powers of primes
up to $a$ and $f(n)\ov{\chi(n)}n^{-it}$ on powers of
larger primes. The weight on the rough part is
$B(d)\ov{\chi(d)}d^{-it}$. Its distance to the trivial
twist up to $y$ is bounded. Apply \eqref{eq:mean} with
that twist, cutoff $b$ and no periodic restriction. The
integral is $C_{a,b}$ and the remaining scalar is $m_b$.

For the other assertion we use the unconditional tail
estimate \cite[Lemma 13.2]{R}. We spell out its application.
For $u=a$ or $b$, represent $H_u$ as a model at the cutoff
$L^{1/4}$ by using $f$ up to $u$ and the exact twist on
powers of every larger prime. One may take threshold $X$
and the same twist weight above $X$. Its distance up to
$X$ is bounded and the conductor is covered eventually.
For $W$ fixed large enough to cover the conductor the cited
lemma replaces this $H_u$ in the product by $C_{W,u}H_W$,
with error tending to zero as $X\to\infty$ then $W\to\infty$.
The neighbors are allowed by the lemma, since each model
without its bounded scalar is multiplicative and so can
also be used as both functions in \eqref{eq:site}.
Now $C_{W,b}=C_{W,a}C_{a,b}$. The scalar relation gives
the result, even if an Euler mean is small.
\end{proof}

\subsection{Reduction to one site}

Call a threshold fast here if $\fast yX$.
If every threshold is fast, apply
\cite[Corollary 2.3]{R} at the supplied pairs with
polynomial heights. It gives \eqref{eq:replacement}
with cutoffs $L^{1/4}$. Lemma~\ref{lem:trim} adjusts
them to \eqref{eq:cut}. The hypotheses on $a,b$ hold by
fast growth.

Suppose there is a counterexample to \eqref{eq:replacement}
under \eqref{eq:two}. After extraction there must therefore
be a site, relabeled $0$, with $y_0\le L^{C_5}$ for a
fixed $C_5$, and all other sites fast. By \eqref{eq:two},
\[
             \log(10+Q+T)=L^{o(1)} .
\]
Choose $R\ge\max(Q,T)$ tending to infinity with
$\log R=L^{o(1)}$ and $\fast{y_0}R$.
For instance one may take $R=\max(Q,T)$ when this tends
to infinity, after extraction, and otherwise enlarge it
sufficiently slowly. Set
\begin{equation}\label{eq:refine}
       H'=\lfloor X/R\rfloor,\qquad
       z'_0=\exp\big(\sqrt{\log y_0\,\log\log(10+R)}\big).
\end{equation}
Then $H'\le H$, $X/H'\sim R$, $\fast{H'}R$,
$\fast{z'_0}R$, $\log z'_0=o(\log y_0)$, and
$z'_0\le L^{1/4}$ eventually. Use Lemma~\ref{lem:trim}
to take $z'_0$ at site zero and $L^{1/4}$ at all other sites,
in the fully modeled product. We still have a positive
lower bound for the error at $H'$. In the rest of this
proof denote these new cutoffs simply by $z_j$.

Replace the fast factors in the original product one at
a time by $m_{j,z_j}H_{j,z_j}$, using
\cite[Theorem 12.1]{R}. Its condition (12.5) is satisfied
because the distance over a subrange of primes up to $y_j$
is bounded and its allowance tends to infinity. Conductors
are bounded and heights polynomial. All other thresholds
tend to infinity and a previously modeled factor is admissible
as above. The total error is $o(1)$ in $\cN_{s,H'}$.
It remains to examine the difference at site zero.

At every other site use \cite[Lemma 13.2]{R} on the two
products separately and cap the valuations at the remaining
finitely many primes at a fixed large integer. This permits
us to replace their $P_{j,z_j}$ by bounded scalars times
functions of bounded period at arbitrarily small limiting
cost. Indeed the factor $P_{j,W}$ uses just these valuations
and units, and after capping is read off a fixed modulus.
Discarding a valuation $\ge l$ at a fixed prime in a fixed
form costs $O_{L_j}(p^{-l}+1/X)$ in global mean, hence a
small local error by \eqref{eq:maximal}. Choose first $W$
then $l$ large relative to the lower bound. The same
periodic approximations and scalars apply to both products.
Dropping the common bounded scalars we conclude that
\begin{equation}\label{eq:left}
 \cN_{s,H'}\left(
     \pi(n)\prod_{j\ne0} L_j(n)^{it_j}
                    (F_0-m_{0,z_0}H_{0,z_0})(L_0(n))\right)\gg1
\end{equation}
for a $\D$-valued $\pi$ of bounded period.

\subsection{The moments forced by the remaining product}

By the triangle inequality at least one of the two arrays
at site zero separately gives such a lower bound on a
subsequence, omitting its scalar if present. For $k\ge2$
apply the unconditional \cite[Proposition 14.1]{R} with
one unspecified site $0$ and all others explicit. A model
at site zero is a permissible multiplicative function,
and the original reading is permitted as well. With
$S=\sum_{j\ne0}t_j$ this gives
\begin{equation}\label{eq:ann}
  \left|\sum_{j\ne0}t_j(\beta_j-\beta_0)\beta_j^a\right|
                 \ll X^{a+1} R^s,\qquad 0\le a< k-1 .
\end{equation}
The point of the factor $\beta_j-\beta_0$ is that we can
now subtract the full height $S$ at the remaining form.
Set
\[
                \Psi(n)=\sum_{j\ne0}t_j\log L_j(n)-S\log L_0(n).
\]
Its zeroth moment is zero. For $1\le b<k$ the moment is
$\sum_{j\ne0}t_j(\beta_j^b-\beta_0^b)$, which is
$O(X^bR^s)$ by expanding the difference of powers and
using \eqref{eq:ann}. For $k=1$ simply put $\Psi=0$.
Expanding the logarithms in $n=Xv$, as in
\eqref{eq:movetaylor}, gives
\begin{equation}\label{eq:der}
               \left|\frac{d^s}{dv^s}\Psi(Xv)\right|\ll R^s
                             \qquad(1\le v\le2).
\end{equation}
Indeed the unscaled moments satisfy the recurrence with
polynomial $\prod_j(z-\beta_j)$, so the tail starting
at order $k$ contributes $O(R^s/X)$ after taking any
fixed number of these derivatives. Slope constants drop out.

Multiply both $F_0(u)$ and $H_{0,z_0}(u)$ by $u^{iS}$.
This changes $f_0$ to $f_0(u)u^{iS}$ and $B_0$ to
$B_0(u)u^{iS}$, and changes $t_0$ to $t_0+S$.
The distance is unchanged. The scalar $m_{0,z_0}$ is
unchanged as well, since the extra factors at
$S_{y_0}(n)/S_{z_0}(n)$ and $R_{y_0}(n)$ multiply to
$R_{z_0}(n)^{iS}$. Now $|t_0+S|\le T\le R$.
Write $D_0(n)$ for the difference at $L_0(n)$ after this
change, including $\pi(n)$. Proposition~\ref{prop:one}
at $H'$ gives $\cN_{s,H'}(D_0)=o(1)$.

The array in \eqref{eq:left} is $D_0(n)\exp(i\Psi(n))$.
For $a=\lfloor\eta H'\rfloor$ at fixed small $\eta>0$,
Proposition~\ref{prop:one} gives also $\cN_{s,a}(D_0)=o(1)$,
since $X/a\asymp_\eta R$ and all growth and height
hypotheses persist. On each block of length $a$ use
Taylor's theorem and \eqref{eq:der} to remove a polynomial
of degree $s-1$, with a remaining exponential differing
from one by $O(\eta^s)$. Thus the block norm is at most
that of $D_0$ plus $O(\eta^s)$. The average of the latter
norms of $D_0$ at the block starts is $o(1)$ and they
are bounded. Applying \eqref{eq:short} after rescaling,
then letting $\eta\downarrow0$, contradicts \eqref{eq:left}.
This proves \eqref{eq:replacement}. No moment other than
the sum was assumed small.

\subsection{Evaluating the model}

Return to the original cutoffs \eqref{eq:cut}.
The profile of $A_0$ follows from
\cite[Theorem 7.2]{E} as in \cite[proof of Corollary 2.3]{R}.
Take $H_{j,z_j}$ as multiplicative functions with
threshold $X$, the same functions for their weights above
$X$, and parameter $\alpha=1$ in that theorem. Their distances to the supplied
twists up to $X$ are bounded by \eqref{eq:distance} since
they equal the twists on prime powers above $z_j$.
The polynomial height bounds suffice in that theorem.
Its internal cutoff $\exp(L^{1/3})$ contains all $z_j$,
so its profinite factors are precisely the $P_{j,z_j}$
and its additional scalars are $\lfloor X\rfloor/X$.
Multiply by $m$ and use \eqref{eq:replacement}, the
triangle inequality and the Lipschitz bound for raising
numbers in $[0,1]$ to power $d_s$. This gives
\eqref{eq:profile}.

\section{Three ways a prescribed formula can fail}\label{sec:examples}

We complete Theorem~\ref{thm:prescribed} without using GRH.
Each construction is made along a subsequence violating
one of the conditions in \eqref{eq:two}. Elsewhere take
trivial data. Throughout put $f_j=1$, $\psi=1$ and use
trivial characters. Unless explicitly changed take the
heights zero and the cofactor weights one.

\subsection{Two elementary estimates}

Let $N\to\infty$, $N\le X$, $y\le(\log N)^C$ with
$y\to\infty$, and $N^{1/4}\le U\le N^{1/2}$. Then
\begin{equation}\label{eq:vanish}
                 \frac1X\sum_{n\le X}R_y(n)^{\pm iU}=o(1).
\end{equation}
Indeed expand $S_y(n)^{\mp iU}$ by \eqref{eq:truncate}
with $\eta=1/8$. At a divisor $d\le X^{1/8}$ the sum
of $n^{\pm iU}$ over its multiples, divided by $X$, is
\[
                    O\left(\frac1{dU}+\frac{1+U\log X}{X}\right)
\]
by comparison with the integral. The weighted sum of
absolute coefficients with weight $1/d$ is
$(\log y)^{O(1)}$ at most, and their unweighted sum
is bounded by \eqref{eq:cost}. The first error tends
to zero by $U\ge N^{1/4}$, the second by $U\le\sqrt X$.

For the next estimate take one or two sites $j\in I$
with $y_j\le(\log N)^C$, and choose $U$ by
Lemma~\ref{lem:resonator} at size $N$ for the largest
of these thresholds. Then $p^{iU}\to1$ at each fixed
prime and $\sum_{p\le y_j}(1-\Re p^{iU})/p\ll_C1$
by \eqref{eq:resonance} and Mertens. For either choice
of signs $\sigma_j\in\{-1,1\}$ one has
\begin{equation}\label{eq:large}
   \left|\frac1X\sum_{n\in J_X}
                 \prod_{j\in I} S_{y_j}(L_j(n))^{\sigma_j iU}\right|
                                                            \gg1 .
\end{equation}
To verify this, use the divisor approximation of
Section~\ref{sec:resonator} with $\eta=1/8$. Each tuple
of conditions $d_j\mid L_j(n)$ is empty or a class,
so \eqref{eq:cost} permits replacing the sum by a Haar
mean as in \eqref{eq:fixedshifts}. At fixed primes
the local integrals tend to one by dominated convergence,
including those dividing the slopes or a determinant.
Outside these exceptions the roots are distinct and
simple. The log modulus of the local mean for all
sufficiently large primes is
\[
        -\sum_{j\in I}\ind_{p\le y_j}
                  \frac{1-\Re p^{iU}}p+O(p^{-2}).
\]
Indeed valuation one has probability $1/p+O(p^{-2})$
at each form, with the roots disjoint when there are two.
This proves \eqref{eq:large}.

\subsection{One rotation on the scale of a window}

Suppose $Q\to\infty$ and $y_a\le(\log Q)^C$.
Use the preceding choice at $N=Q$ and take
$B_a(d)=d^{iU}$. The prescribed heights are zero.
Then $m_{a,z_a}=o(1)$ by \eqref{eq:vanish}, but
\[
              A(n)L_a(n)^{-iU}=S_{y_a}(L_a(n))^{-iU}
\]
has a large mean by \eqref{eq:large}. On a partition
of $J_X$ into blocks of lengths between $H$ and $2H$,
$L_a(n)^{-iU}$ has variation $O(U/Q)=o(1)$ on each.
Thus the weighted average of the absolute block means
of $A$ is large. By \eqref{eq:means} each mean is controlled
by its block norm, and each block is admissible at all
its points. Hence $\cN_{s,H}(A)\gg1$ for every $s\ge1$.

\subsection{A large allowed height on constant data}

Suppose $T\to\infty$ and $y_a\le(\log T)^C$.
Set $N=\min(X,T)$, so $y_a\le(\log N)^{O_{C,D}(1)}$
eventually by $T\le X^D$. Keep $A=1$ and take just
the prescribed height $t_a=U$ chosen at this $N$.
The distance is bounded by construction, the height
obeys \eqref{eq:box}, and
\[
               m_{a,z_a}=\frac1X\sum_{n\le X}R_{z_a}(n)^{-iU}=o(1)
\]
by \eqref{eq:vanish} with $z_a$ in place of $y$.
Here even the observed norm is identically one on
every interval. The alternatives $Q\ge T$ and $T\ge Q$
show that these first two examples suffice whenever
the first condition of \eqref{eq:two} fails.

\subsection{Two opposite rotations}

If the second condition fails, there are two distinct
sites $a,b$ with $y_a,y_b\le L^C$ on a subsequence.
Use $N=X$ and
\[
                         B_a(d)=d^{iU},\qquad B_b(d)=d^{-iU}
\]
with prescribed heights zero. This cancellation mechanism
appears in \cite[Section 18]{R}. Both scalars tend to zero
by \eqref{eq:vanish}. Yet, up to a fixed-in-$n$ phase,
\[
             L_a(n)^{iU}L_b(n)^{-iU}
               = (a_a/a_b)^{iU}
                   \left(\frac{n+\beta_a}{n+\beta_b}\right)^{iU},
          \qquad
        \left(\frac{n+\beta_a}{n+\beta_b}\right)^{iU}
                                            =1+O(U/X) .
\]
By \eqref{eq:large}, $A$ has a large mean on $J_X$
itself. This interval is admissible for every $H$.

In all three cases $\cN_{s,H}(A)$ is bounded below and
$|m|\to0$. The triangle inequality disproves
\eqref{eq:replacement}, and Jensen's inequality disproves
\eqref{eq:profile}. This completes Theorem~\ref{thm:prescribed}.
The single rotation can itself be detected by a different
height. The signs in Theorem~\ref{thm:signs} show why
changing the height need not repair detection in general.

\subsect{Assistance and verification}
OpenAI Codex (GPT-6) provided substantial assistance in
formulating the problems, developing the proofs and examples,
writing the manuscript, checking the sources and carrying
out the internal reviews. These are proposed proofs. No part
is claimed to have been verified and understood by a human.
The new results here have not been formally verified in Lean.

\end{document}